\documentclass[11pt]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,xltabular,placeins}
\usepackage{cite}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The automorphism group of an extremal [72,36,16] code is trivial},
  pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{lettheorem}{Theorem}
\newenvironment{theoremx}[1]{\renewcommand{\thelettheorem}{#1}\lettheorem}{\endlettheorem}
\newtheorem*{maintheorem*}{Main Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Bad}{\operatorname{Bad}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arch}[1]{\nolinkurl{order2/#1}}

\title{The automorphism group of an extremal $[72,36,16]$ code is trivial}
\author{Tejasvi Singh Tomar}

\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{}

\begin{document}

\begin{abstract}
Whether a binary doubly-even self-dual $[72,36,16]$ code exists is a question raised by Sloane in
1973. A series of papers, surveyed by Borello, shows that the automorphism group of such a code is
trivial or isomorphic to $C_2$, $C_3$, $C_2\times C_2$ or~$C_5$. We prove that such a code has no
automorphism of order $2$, $3$ or~$5$, and hence no nontrivial automorphism. Each such automorphism
reduces the problem to a finite computer search. For order~$2$ the search runs over symmetric
bilinear forms on the $41$ self-dual $[36,18,8]$ codes. An automorphism of order~$3$ leads to a
search over labellings of the Hermitian self-dual $[24,12,8]$ codes over~$\F_4$ by the extended Golay
code. Order~$5$ reduces to $7\times7$ unitary matrices over~$\F_{16}$. Along the way we classify the
Hermitian self-dual $[24,12,8]$ codes over~$\F_4$: there are $26\,924\,931$ of them up to monomial
equivalence.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A binary linear code $C=C^\perp\le\F_2^n$ is \emph{doubly-even self-dual}, or of Type~II, if all
its weights are divisible by~$4$. Its minimum weight satisfies $d\le4\lfloor n/24\rfloor+4$
\cite{MS73} (see also \cite[Sect.~9, Thm.~26]{RS98}), and $C$ is \emph{extremal} if equality holds. Extremal codes of
lengths $24$ and $48$ exist: the extended Golay code and the extended quadratic residue code of
length~$48$. Whether an extremal code of length~$72$, that is, a doubly-even self-dual
$[72,36,16]$ code, exists is a question of Sloane~\cite{Sloane73}. It is still open.

Conway and Pless~\cite{CP82} restricted the odd primes dividing the order of the automorphism group of
such a code to $3$, $5$, $7$, $11$, $17$ and~$23$, and Bouyuklieva~\cite{Bou02} showed that its
involutions have no fixed points. Further papers excluded the primes $23$, $17$, $11$ and~$7$
\cite{Pless82,PT82,HY87,FN12}, restricted the possible orders \cite{Bou04,BOW06,Yor06,OW11}, and
excluded elements of order $4$, $6$, $8$, $9$ and~$10$ \cite{YY14,Bor12,Nebe12,Yan12} and several
small groups \cite{Nebe12,FN12,BDN13,Bor14}. Together they show that
the automorphism group is trivial or isomorphic to $C_2$, $C_3$, $C_2\times C_2$ or~$C_5$ (see
Borello's survey~\cite[Thm.~6.3]{Bor15}). Two arXiv preprints that claimed stronger results were
withdrawn by their authors \cite{DKY13,Jan22}. We exclude all four groups.

\begin{maintheorem*}
The automorphism group of a binary doubly-even self-dual $[72,36,16]$ code is trivial.
\end{maintheorem*}

\begin{theoremx}{A}\label{thm:A}
A binary doubly-even self-dual $[72,36,16]$ code has no automorphism of order~$5$.
\end{theoremx}

\begin{theoremx}{B}\label{thm:B}
A binary doubly-even self-dual $[72,36,16]$ code has no automorphism of order~$3$.
\end{theoremx}

\begin{theoremx}{C}\label{thm:C}
There are exactly $26\,924\,931$ Hermitian self-dual $[24,12,8]$ codes over~$\F_4$ up to
monomial equivalence, and exactly $13\,485\,816$ up to monomial equivalence and conjugation.
\end{theoremx}

For a fixed-point-free involution~$a$ of such a code, the words fixed by~$a$ are constant on the
$36$ cycles of~$a$. Keeping one coordinate of each cycle gives the \emph{contracted fixed code}
of~$a$. By (L2) and~(L3) in Section~\ref{sec:klein} it is a self-dual $[36,18,8]$ code, and there are
exactly $41$ such codes up to equivalence.

\begin{theoremx}{D}\label{thm:D}
Let $Y$ be one of the $41$ self-dual $[36,18,8]$ codes. No binary doubly-even self-dual
$[72,36,16]$ code has a fixed-point-free involution whose contracted fixed code is equivalent
to~$Y$.
\end{theoremx}

\begin{proof}[Proof of the Main Theorem]
By the results quoted above it suffices to exclude the four nontrivial groups. By (L1) in
Section~\ref{sec:klein} every involution of such a code is fixed-point-free, so by
Theorem~\ref{thm:D} the group contains no involution. This excludes $C_2$ and $C_2\times C_2$. Theorems~\ref{thm:A}
and~\ref{thm:B} exclude $C_5$ and~$C_3$.
\end{proof}

In particular, an extremal code of length~$72$ cannot be found by methods that assume a nontrivial
automorphism.

Altunbulak Aksu, Hafezieh and Tuvay~\cite{AHT25} obtain structural results on such a code with a
fixed-point-free involution. Theorem~\ref{thm:B} confirms Conjecture~5.5 of the preprint~\cite{AAHT26}, which predicts that the
automorphism group of such a code is not generated by an automorphism of order~$3$.

Each of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:D} is proved by replacing the code with an
object attached to the cycles of an automorphism of prime order, and by showing with an exhaustive
computer search that no such object gives minimum weight~$16$. For order~$5$ the fixed subcode comes from
$e_8\oplus e_8$ and the rest of the code is described by a $7\times7$ unitary matrix over~$\F_{16}$
(Section~\ref{sec:five}). For order~$3$ the fixed subcode is the tripled extended Golay code and the
rest of the code is a Hermitian self-dual $[24,12,8]$ code~$E$ over~$\F_4$. We classify these codes
(Theorem~\ref{thm:C}, Section~\ref{sec:class}) and test each class for a labelling of its coordinates
by the points of the
Golay code under which no support of a word of weight~$8$ meets an octad in more than $6$ points, no
support of a word of weight~$10$ contains an octad and no support of a word of weight~$12$ is a
dodecad (Section~\ref{sec:three}). For an involution~$a$ we use results of Bouyuklieva and Nebe to
describe the code by a symmetric bilinear form on the contracted fixed code of~$a$, with one syndrome
condition for each word of weight $8$, $10$ or~$12$ (Sections~\ref{sec:klein} and~\ref{sec:two}). In
Section~\ref{sec:klein} a second involution~$b$ makes the form invariant under the involution that
$b$ induces on the contracted fixed code, and the resulting search proves
Proposition~\ref{prop:klein}, a separate check of the case $C_2\times C_2$.

The proofs are computer-assisted, and Section~\ref{sec:verification} summarises the computations and
how they were checked. The reductions and the final deduction are also formalized in Lean~4 with
Mathlib, and the formal proof assumes only results from the literature and the outcomes of the
computations for Theorems~\ref{thm:A}--\ref{thm:D} (Section~\ref{sec:verification}).

\subsection*{Conventions}
All codes are binary unless stated otherwise. For $x\in\F_2^n$ we write $|x|$ for the weight,
$\supp x$ for the support and $\ip{x}{y}=\sum_ix_iy_i$. We identify a set of coordinates with
its characteristic vector, so that $|x\cap y|$ is the number of common coordinates of $x$
and~$y$. A permutation $p$ of the coordinates acts by $(xp)_{p(i)}=x_i$, and $\Aut(C)$ is the
group of permutations $p$ with $Cp=C$. Two codes are equivalent if a permutation maps one onto
the other. Throughout, $C$ denotes a doubly-even self-dual $[72,36,16]$ code. We use the
identity $|x+y|=|x|+|y|-2|x\cap y|$ without comment.

\section{Automorphisms of order 5}\label{sec:five}

\subsection{Decomposition}\label{ssec:decomp}
Let $g\in\Aut(C)$ have order~$5$. By Conway and Pless~\cite{CP82} (see also
\cite[\S V.A]{FN12}), $g$ has $14$ cycles of length~$5$ and two fixed points. We number the
coordinates so that the $i$-th cycle is $\{5i,\dots,5i+4\}$ for $0\le i\le 13$, with $g$ acting
on it as the cyclic shift, and the fixed points are $70$ and~$71$.

Let $F=\{v\in C:vg=v\}$, and let $E$ be the set of $v\in C$ that vanish on the fixed points and
have even weight on each cycle. Then $C=F\oplus E$ and $F\perp E$ \cite{Huf82,Yor83}, and both
summands have a simple description.
\begin{itemize}
\item $F=\varphi_0(C_0)$, where $\varphi_0(a,x)$ repeats $a_i$ on the $i$-th cycle and places
$x\in\F_2^2$ on the fixed points. The code $C_0\le\F_2^{16}$ is self-dual~\cite{Huf82}, and
$|\varphi_0(a,x)|=5|a|+|x|$.
\item $E=\varphi_1(C_1)$ with $C_1\le\F_{16}^{14}$. Here
$\F_{16}=\F_2[t]/(t^4+t^3+t^2+t+1)$ is identified with the even-weight code of length~$5$ by
$\psi(p(t))=p(t)\,(t+t^2+t^3+t^4)$ in $\F_2[t]/(t^5-1)$, and $\varphi_1$ applies $\psi$ on each
cycle. Multiplication by~$t$ is the action of~$g$. The code $C_1$ is $\F_{16}$-linear and
self-dual for the Hermitian form $\ip{u}{v}=\sum_iu_i\bar v_i$ with $\bar y=y^4$
\cite[Sect.~II, Lemmas~2.2 and~2.5]{FN12}.
\end{itemize}
The norm $N(y)=y\bar y=y^5$ maps $\F_{16}^\times$ onto $\F_4^\times$. Its fibres are the three
cosets of the group $\mu_5$ of fifth roots of unity, which we call \emph{norm classes}: class~$1$
is $\mu_5$, class~$2$ contains $1+t$, and class~$3$ contains $1+t^2$. For $y\ne0$ we have
$|\psi(y)|=4$ if $y\in\mu_5$ and $|\psi(y)|=2$ otherwise.

\subsection{The fixed code}\label{ssec:fixed}

\begin{lemma}\label{lem:C0}
Up to a permutation of the cycles and of the fixed points, $C_0=e_8\oplus e_8$, with one fixed
point in each component.
\end{lemma}

\begin{proof}
Each nonzero $(a,x)\in C_0$ satisfies $5|a|+|x|\ge16$ and $5|a|+|x|\equiv0\pmod4$. Hence
$|a|+|x|\equiv0\pmod4$ and $|a|\ge3$, so $C_0$ is a doubly-even self-dual $[16,8,4]$ code. A
word with $x=(1,1)$ has $|a|\ge6$, so no word of weight~$4$ in~$C_0$ contains both fixed
points. The doubly-even self-dual codes of length~$16$ are $e_8\oplus e_8$ and~$d_{16}^+$, with
automorphism groups of orders $2\cdot1344^2$ and $2^7\cdot8!$ \cite[Sect.~11]{RS98}.
Indeed,
$16!/|\Aut(e_8\oplus e_8)|+16!/|\Aut(d_{16}^+)|=5\,791\,500+4\,054\,050=9\,845\,550
=\prod_{i=0}^{6}(2^i+1)$, which is the number of doubly-even self-dual codes of length~$16$ by the
mass formula \cite[Sect.~2.2]{RS98}.
Each pair of coordinates of $d_{16}^+$ lies in a word of weight~$4$. In $e_8\oplus e_8$ exactly
the pairs inside one component do. The claim follows because $\Aut(e_8)$ is transitive on the
coordinates. This is equivalent to~\cite[Lemma~5.1]{FN12}.
\end{proof}

From now on $C_0=e_8\oplus e_8$. The cycles split into two sides $A$ and~$B$ of seven cycles
each. We number the cycles of each side $0,\dots,6$ and regard them as the points of a Fano plane
with lines
\[
\{0,1,3\},\ \{1,2,4\},\ \{2,3,5\},\ \{3,4,6\},\ \{4,5,0\},\ \{5,6,1\},\ \{6,0,2\}.
\]
The words of~$e_8$ on one side are the $16$ pairs $(S,x)$, with $S$ a set of cycles and $x$ the
value at the fixed point: $(\emptyset,0)$, $(L,1)$ and $(\overline L,0)$ for the seven lines~$L$,
and $(\{0,\dots,6\},1)$.

\subsection{Reduction to a unitary matrix}\label{ssec:unitary}
For $v\in\F_{16}^7$ let $w_i=|\psi(v_i)|$ and
\[
M(v)=\min_{(S,x)}\Bigl(5|S|+x+\sum_{i\notin S}w_i-\sum_{i\in S}w_i\Bigr),
\]
the minimum over the $16$ words $(S,x)$ of~$e_8$. The expression in brackets is the weight, on
one side, of $\varphi_0(S,x)+\varphi_1(v)$. Thus $M(v)$ is the distance from $\varphi_1(v)$ to
the copy of~$e_8$ on that side, and it depends only on the norm classes of the entries of~$v$.
It follows at once from the definition that $M(v)$ is even, because
$5|S|+x\equiv|S|+x\equiv0\pmod 2$ for each word of~$e_8$ and each $w_i$ is even. Moreover,
$M(v)\ge2$ for $v\ne0$: the term with $S=\emptyset$ is $\sum_iw_i\ge2$, and every other term is
at least $5|S|+x-4|S|=|S|+x\ge4$.

\begin{lemma}\label{lem:split}
The code $C$ has minimum weight at least~$16$ if and only if
\begin{equation}\label{eq:star}
M(c_A)+M(c_B)\ge16\qquad\text{for every nonzero }c=(c_A,c_B)\in C_1.
\end{equation}
\end{lemma}

\begin{proof}
Each word of $C$ is $\varphi_0(u,u')+\varphi_1(c)$ with $(u,u')\in e_8\oplus e_8$ and
$c\in C_1$. Its weight is the sum of its weights on the two sides, and for fixed~$c$ the minimum
over $(u,u')$ is $M(c_A)+M(c_B)$. The nonzero words with $c=0$ are the words $\varphi_0(a,x)$
with $0\ne(a,x)\in e_8\oplus e_8$. Their weight $5|a|+|x|$ is at least~$16$, because a word of
weight~$4$ of $e_8\oplus e_8$ contains at most one fixed point.
\end{proof}

\begin{lemma}\label{lem:noheavy}
No nonzero $v\in\F_{16}^7$ with $\ip{v}{v}=0$ satisfies $M(\lambda v)\ge16$ for all
$\lambda\in\F_{16}^\times$.
\end{lemma}

\begin{proof}
Let $W=\sum_iw_i$ and $W_L=\sum_{i\in L}w_i$. The terms with $S=\emptyset$, $S=\{0,\dots,6\}$,
$S=L$ and $S=\overline L$ show that $M(v)\ge16$ implies $16\le W\le20$ and
$(W-4)/2\le W_L\le W/2$ for each line~$L$. Let $h=|\supp v|$, and let $n_1,n_2,n_3$ be the
numbers of entries in the three norm classes. Multiplication by~$\lambda$ permutes the norm
classes cyclically, and $W=2h+2n_r$ when class~$r$ is mapped to~$\mu_5$. Hence
$8\le h+n_r\le10$ for $r=1,2,3$. Summing over~$r$ gives $24\le4h\le30$, so $h\in\{6,7\}$.
We have $\ip{v}{v}=n_1+n_2N(1+t)+n_3N(1+t^2)$, and $1$, $N(1+t)$, $N(1+t^2)$ are the three
nonzero elements of~$\F_4$. Their only linear relation over~$\F_2$ is that their sum is~$0$, so
isotropy gives $n_1\equiv n_2\equiv n_3\pmod2$.

If $h=6$, then $(n_1,n_2,n_3)=(2,2,2)$, so $W=16$ and $6\le W_L\le8$ after each scaling. Take a
line through the zero entry. One of its other two entries must lie in~$\mu_5$ after each of the
three scalings, which is impossible because the three scalings map different classes
to~$\mu_5$. If $h=7$, then $(n_1,n_2,n_3)$ is a permutation of $(1,3,3)$. After the scaling that
maps a class with three entries to~$\mu_5$ we have $W=20$, and $8\le W_L\le10$ means that each
line contains one or two of these three entries. No set of three points of the Fano plane meets
every line in one or two points: a line meets itself in three points, and a non-collinear triple
misses exactly one line.
\end{proof}

Suppose that $C_1$ contains a nonzero word $c=(c_A,0)$. Then $\lambda c\in C_1$ for all
$\lambda\ne0$, and $M(0)=0$, so~\eqref{eq:star} gives $M(\lambda c_A)\ge16$. Moreover
$\ip{c_A}{c_A}=\ip{c}{c}=0$. This contradicts Lemma~\ref{lem:noheavy}, and the same argument
applies to words $(0,c_B)$. Hence the projection of $C_1$ onto the coordinates of~$A$ is
injective, so it is bijective, and $C_1=\{(a,aU):a\in\F_{16}^7\}$ for an invertible $7\times7$
matrix~$U$. Since $\ip{(a,aU)}{(a',a'U)}=a(I+UU^*)a'^*$ with $U^*=\bar U^{\mathsf T}$, the code
$C_1$ is Hermitian self-dual if and only if $UU^*=I$. Together with Lemma~\ref{lem:split} this
reduces Theorem~\ref{thm:A} to a finite statement.

\begin{proposition}\label{prop:finite}
There is no $7\times7$ matrix $U$ over $\F_{16}$ with $UU^*=I$ such that $M(a)+M(aU)\ge16$ for
every nonzero $a\in\F_{16}^7$.
\end{proposition}

\subsection{Symmetries and normal form}\label{ssec:sym}
The following maps preserve unitarity and the condition of Proposition~\ref{prop:finite}. Each
of them is induced by a permutation of the $72$ coordinates that maps $\varphi_0(e_8\oplus e_8)$
to itself and normalises~$\langle g\rangle$.
\begin{enumerate}
\item[(a)] $U\mapsto D_1^{-1}UD_2$ with $D_1,D_2$ diagonal with entries in~$\mu_5$ (cyclic
shifts inside cycles).
\item[(b)] $U\mapsto P_1^{-1}UP_2$ with $P_1,P_2$ the permutation matrices of collineations of
the Fano plane (automorphisms of $e_8\oplus e_8$ that fix both fixed points).
\item[(c)] The Frobenius map $y\mapsto y^2$ applied to all entries (the permutation $k\mapsto2k$
inside each cycle, which conjugates $g$ to a power of~$g$).
\end{enumerate}
The \emph{pattern} of $v\in\F_{16}^7$ is the vector of norm classes of its entries, with~$0$ for
a zero entry, read as the base-$4$ integer $\sum_jc_j4^j$. The Frobenius map fixes class~$1$ and
interchanges classes $2$ and~$3$. The \emph{key} of a row is the smallest pattern among its
images under the collineations and the Frobenius map. The rows of~$U$ are indexed by the
coordinates of~$A$, which we process in the order $0,1,3,2,4,5,6$. The row of the $d$-th
coordinate in this order is the row at depth~$d$.

\begin{lemma}\label{lem:normal}
Every matrix $U$ as in Proposition~\ref{prop:finite} is mapped by the symmetries (a)--(c) to one
with the following properties, which define the \emph{normal form}.
\begin{enumerate}
\item[(i)] The row at depth~$0$ has the smallest key among all rows.
\item[(ii)] The pattern of the row at depth~$0$ equals its key.
\item[(iii)] Scan the nonzero entries row by row in order of depth, and within a row in order of
column. Each scanned entry is an edge of a bipartite graph on the rows and columns. Every entry
that joins two different components of the graph built from the earlier entries is the
representative of its norm class. The representatives are $1$, $1+t$ and $1+t^2$ for the
classes $1$, $2$ and~$3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Property~(i) is reached by (b) on~$A$, since the collineation group is transitive on points.
Then (b) on~$B$ and~(c) give~(ii). These maps change no key, so (i) is kept. For~(iii) we
process the joining entries in scanning order. When an entry joins two components, we apply~(a)
with $D_1=D_2$ equal to some $\zeta\in\mu_5$ on the rows and columns of the component being
attached and to~$1$ elsewhere. This multiplies the joining entry by $\zeta$ or~$\zeta^{-1}$, so a
suitable~$\zeta$ moves it to the representative of its class. An entry with both ends inside one
component is multiplied by $\zeta^{-1}\zeta=1$ or by~$1$, so it does not change. Each
earlier scanned nonzero entry touching the attached component lies inside it, so no earlier
normalisation is undone. Scalings by~$\mu_5$ change no pattern, so (i) and~(ii) are kept.
\end{proof}

In particular, the first nonzero entry of each row is the representative of its class, since
its row vertex is still isolated when it is scanned. All nonzero entries of the row at depth~$0$
have this property. By~(ii) the row at depth~$0$ is therefore determined by its key, and seven
keys occur (Table~\ref{tab:five}).

\subsection{The search}\label{ssec:search}
Every row $u$ of~$U$ satisfies $\ip{u}{u}=1$. For a unit vector $e_i$ we have
$M(\lambda e_i)=|\psi(\lambda)|$, since the term with $S=\emptyset$ is $|\psi(\lambda)|\le4$ and
every other term is at least $|S|+x\ge4$. So the word $(\lambda e_i,\lambda u)$ of~$C_1$, with
$u$ the row of~$e_i$, gives $M(\lambda u)\ge16-|\psi(\lambda)|$ for all $\lambda\ne0$. Let $R$ be the set of $u\in\F_{16}^7$ with $\ip{u}{u}=1$ and $M(\lambda u)\ge16-|\psi(\lambda)|$ for all $\lambda\ne0$.
A computer enumeration gives $|R|=42\,437\,500$ (Table~\ref{tab:five}). The search builds $U$ row by
row in order of depth. A candidate
$u\in R$ for the row at depth~$d$ must satisfy three tests.
\begin{enumerate}
\item It is orthogonal to the earlier rows, its key is at least the key of the row at
depth~$0$, and the rows so far satisfy condition~(iii) of Lemma~\ref{lem:normal}.
\item Pair test: $M(\lambda e_k+\mu e_d)+M(\lambda u_k+\mu u)\ge16$ for the row $u_k$ at each
depth $k<d$ and all $\lambda,\mu\ne0$. Here $e_k$ and $e_d$ are the unit vectors of the
coordinates at depths $k$ and~$d$.
\item Full test: $M(a)+M(aU)\ge16$ for every $a$ supported on the coordinates at depths
$0,\dots,d$ with $a_d\ne0$, where $aU$ uses the rows chosen so far.
\end{enumerate}
Each test is a necessary condition for a solution, by Lemma~\ref{lem:normal} and the conditions of
Proposition~\ref{prop:finite}. The full test is shortened in three ways, none of which changes its outcome. Multiplying $a$ by an
element of~$\mu_5$ changes no pattern, so the coefficient $a_d$ runs over one element of each
norm class. Words with at most one nonzero coefficient at depths below~$d$ are covered by the
definition of~$R$ and the pair test. Words with $M(a)\ge14$ pass, because the rows are
orthonormal, hence $aU\ne0$ and $M(aU)\ge2$.

\begin{table}[ht]
\caption{The search of \S\ref{ssec:search}. For each key, numbered $0$ to~$6$ (the pattern $c_0\dots c_6$ of the row
at depth~$0$): the number of rows of~$R$ with this key, the number of rows of~$R$ that are orthogonal to the row
at depth~$0$ and pass the pair test with it (no normal-form condition), and the number of partial matrices with $k$ rows in normal form
that pass all tests. No partial matrix has six or seven rows.}\label{tab:five}
\centering\small
\begin{tabular}{@{}clrrrrrr@{}}\toprule
key & pattern & rows in~$R$ & depth-$1$ rows & $k=2$ & $k=3$ & $k=4$ & $k=5$\\\midrule
0 & 3211110 & 2\,625\,000 & 1\,479\,340 & 59\,212 & 107\,673\,776 & 3\,110\,422\,096 & 32\\
1 & 3222110 & 2\,625\,000 & 1\,502\,120 & 56\,244 & 96\,310\,444 & 2\,578\,475\,424 & 24\\
2 & 2211111 & 3\,281\,250 & 1\,280\,920 & 215\,560 & 274\,462\,160 & 5\,635\,916\,128 & 0\\
3 & 2222111 & 4\,375\,000 & 1\,303\,950 & 204\,630 & 250\,782\,852 & 4\,940\,763\,168 & 96\\
4 & 3322111 & 13\,125\,000 & 1\,299\,570 & 176\,930 & 187\,177\,548 & 3\,190\,216\,136 & 40\\
5 & 3132211 & 3\,281\,250 & 1\,293\,840 & 100\,736 & 62\,330\,048 & 639\,280\,128 & 0\\
6 & 3322221 & 13\,125\,000 & 1\,331\,590 & 83\,400 & 43\,176\,320 & 366\,603\,888 & 0\\\midrule
all & & 42\,437\,500 & & 896\,712 & 1\,021\,913\,148 & 20\,461\,676\,968 & 192\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
By Lemma~\ref{lem:normal} a solution can be assumed to be in normal form. Its first $k$ rows then
form a partial matrix that passes all tests, for each~$k$. The search finds no such partial
matrix with six rows (Table~\ref{tab:five}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemmas~\ref{lem:C0}--\ref{lem:noheavy}, an extremal code with an automorphism of order~$5$
yields a matrix as in Proposition~\ref{prop:finite}, and no such matrix exists.
\end{proof}

\section{Fixed-point-free involutions and Klein four-groups}\label{sec:klein}

This section describes a code with a fixed-point-free involution by a bilinear form on its contracted
fixed code, the model that Section~\ref{sec:two} also uses, and then adds a second involution. As in
the proof of the Main Theorem, Theorem~\ref{thm:D} excludes subgroups $C_2\times C_2$ of $\Aut(C)$,
and Proposition~\ref{prop:klein} checks this case by a much smaller computation that
does not use the searches of Section~\ref{sec:two}. Let $V=\langle a,b\rangle\le\Aut(C)$ be a
subgroup isomorphic to $C_2\times C_2$. The reduction uses three results from the literature.
\begin{enumerate}
\item[(L1)] Every involution in $\Aut(C)$ is fixed-point-free \cite{Bou02}.
\item[(L2)] Let $a\in\Aut(C)$ be a fixed-point-free involution. Then $C$ is a free
$\F_2\langle a\rangle$-module, and the fixed code $C(a)=\{c\in C:ca=c\}$, contracted to one
coordinate for each cycle of~$a$, is a self-dual $[36,18,8]$ code \cite[Thm.~3.1]{Nebe12}.
\item[(L3)] Up to equivalence there are exactly $41$ self-dual $[36,18,8]$ codes
\cite{AMG08,HM12}.
\end{enumerate}
With $u=1+a$ the group algebra $\F_2\langle a\rangle$ is the ring $\F_2+u\F_2$, so (L2) says that
$C$ is a free linear code of length~$36$ over this ring. This formulation of codes with a
fixed-point-free involution goes back to Dougherty, Gaborit, Harada and Sol\'e~\cite{DGHS99}.
By (L1) the elements $a$, $b$ and $ab$ are fixed-point-free.

\subsection{The model}\label{ssec:model}
We label the coordinates $(i,e)$ with $1\le i\le36$ and $e\in\F_2$ so that $a(i,e)=(i,e+1)$. A
vector $c\in\F_2^{72}$ is written $c=(u\mid v)$ with $u_i=c_{(i,0)}$ and $v_i=c_{(i,1)}$. The
sets $\{(i,0),(i,1)\}$ are the cycles of~$a$, and we call them \emph{pairs}. The contracted fixed
code of~$a$ is $Y=\{u:(u\mid u)\in C\}$. Its all-one word is denoted~$\mathbf 1$. Since $Y$ is
self-dual, all its weights are even and $\mathbf 1\in Y$.

\begin{definition}\label{def:CB}
Let $Y\le\F_2^{36}$ be self-dual and let $B$ be a bilinear form on~$Y$. Put
\[
C_B=\bigl\{(z\mid z+y):\ y\in Y,\ z\in\F_2^{36},\ \ip{z}{y'}=B(y,y')\text{ for all }y'\in Y\bigr\}.
\]
\end{definition}

Since $Y=Y^\perp$, the map $z\mapsto\ip{z}{\cdot}|_Y$ from $\F_2^{36}$ to the dual space of~$Y$
is onto with kernel~$Y$. Hence, for each $y\in Y$, the admissible $z$ form a coset $z_0(y)+Y$,
and $z_0\colon Y\to\F_2^{36}$ can be chosen linear. Thus $C_B$ is a linear code of
dimension~$36$, and its words with $y=0$ are the words $(x\mid x)$ with $x\in Y$.

\begin{lemma}\label{lem:model}
Let $a\in\Aut(C)$ be a fixed-point-free involution, with coordinates labelled as above, and let
$Y$ be its contracted fixed code. Then $C=C_B$ for a unique bilinear form $B$ on~$Y$.
\end{lemma}

\begin{proof}
By~(L2), $Y$ is self-dual and $C$ is a free $\F_2\langle a\rangle$-module. In a free module the
kernel and the image of $1+a$ coincide, so $\{c+ca:c\in C\}=C(a)$. Let $\sigma(u\mid v)=u+v$.
For $c=(u\mid v)$ we have $c+ca=(u+v\mid u+v)$, so $\sigma(c)$ is the contraction of $c+ca$.
Hence $\sigma(C)=Y$, and the kernel of $\sigma$ on~$C$ is $C(a)=\{(x\mid x):x\in Y\}$. For
$y\in Y$ choose $(z_y\mid z_y+y)\in C$. Then $z_y$ is determined modulo~$Y$, the map
$y\mapsto z_y$ can be chosen linear, and $B(y,y')=\ip{z_y}{y'}$ is a well-defined bilinear form
on~$Y$. By construction $C\subseteq C_B$, and both codes have dimension~$36$. The code $C_B$
determines $z_0(y)$ modulo~$Y$, hence~$B$.
\end{proof}

\begin{lemma}\label{lem:sdde}
Let $Y\le\F_2^{36}$ be self-dual and let $B$ be a bilinear form on~$Y$.
\begin{enumerate}
\item[(a)] Let $y\in Y$ have support~$S$, and let $z\in z_0(y)+Y$. Then
$|(z\mid z+y)|=|y|+2|z\setminus S|$, where $|z\setminus S|$ is the number of coordinates
outside~$S$ at which $z$ is~$1$.
\item[(b)] $C_B$ is self-dual if and only if $B$ is symmetric.
\item[(c)] If $B$ is symmetric, then $C_B$ is doubly-even if and only if
\begin{equation}\label{eq:diag}
B(y,y)\equiv|y|/2+B(y,\mathbf 1)\pmod 2
\end{equation}
for all $y$ in a basis of~$Y$.
\item[(d)] The involution $a$ is an automorphism of $C_B$, with contracted fixed code~$Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a pair $i\in S$ exactly one of $z_i$ and $z_i+y_i$ equals~$1$. On a pair $i\notin S$
both equal~$z_i$.

(b) For $c=(z\mid z+y)$ and $c'=(z'\mid z'+y')$ in $C_B$,
\[
\ip{c}{c'}=\ip{z}{z'}+\ip{z+y}{z'+y'}=\ip{z}{y'}+\ip{y}{z'}+\ip{y}{y'}=B(y,y')+B(y',y),
\]
since $\ip{y}{y'}=0$. So $C_B$ is self-orthogonal if and only if $B$ is symmetric, and it has
dimension~$36$.

(c) Let $y$, $S$ and $z$ be as in~(a). Since $\mathbf 1\in Y$ and $y\in Y$, we have
$|z\setminus S|=|z|-|z\cap S|\equiv\ip{z}{\mathbf 1}+\ip{z}{y}=B(y,\mathbf 1)+B(y,y)\pmod2$.
By~(a), all words $(z\mid z+y)$ with a given~$y$ have weight divisible by~$4$ if and only if
$q(y)=B(y,y)+B(y,\mathbf 1)+|y|/2$ is even. For symmetric~$B$ the map $q$ is additive on~$Y$
modulo~$2$: the cross terms of $B(y+y',y+y')$ cancel, and $|y+y'|/2=|y|/2+|y'|/2-|y\cap y'|$
with $|y\cap y'|$ even. Hence $q\equiv0$ on~$Y$ if and only if $q\equiv0$ on a basis.

(d) We have $(z\mid z+y)a=(z+y\mid z)$ and $z+y\in z_0(y)+Y$. The words fixed by~$a$ are those
with $y=0$.
\end{proof}

\subsection{The second involution}\label{ssec:second}
For a permutation $\beta$ of $\{1,\dots,36\}$ and $y\in\F_2^{36}$ we write $y\beta$ for the
permuted vector, $(y\beta)_{\beta(i)}=y_i$.

\begin{lemma}\label{lem:second}
Let $C=C_B$ as in Lemma~\ref{lem:model}, and let $b\in\Aut(C)$ be an involution that commutes
with~$a$ such that $b$ and $ab$ are fixed-point-free.
\begin{enumerate}
\item[(a)] There are a fixed-point-free involution $\beta\in\Aut(Y)$ and $t\in\F_2^{36}$ with
$b(i,e)=(\beta(i),e+t_i)$ and $t_i=t_{\beta(i)}$.
\item[(b)] After relabelling the two coordinates of some pairs, $t=0$. The relabelling commutes
with~$a$, and the contracted fixed code of~$a$ is still~$Y$.
\item[(c)] If $t=0$, then $b\in\Aut(C_B)$ if and only if $B(y\beta,y'\beta)=B(y,y')$ for all
$y,y'\in Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $b$ commutes with~$a$, it maps pairs to pairs, so $b(i,e)=(\beta(i),e+t_i)$ for a
permutation~$\beta$. From $b^2=1$ we get $\beta^2=1$ and $t_i=t_{\beta(i)}$. If $\beta(i)=i$,
then $b$ fixes both coordinates of pair~$i$ (if $t_i=0$) or acts on it as~$a$ (if $t_i=1$), and
then $b$ or $ab$ has a fixed point. Hence $\beta$ is fixed-point-free. The involution $b$ maps
$C(a)$ to itself, and $(x\mid x)b=(x\beta\mid x\beta)$, so $Y\beta=Y$.

(b) For each $\beta$-orbit $\{i,j\}$ with $t_i=t_j=1$, interchange the labels $(j,0)$
and~$(j,1)$. If $s$ denotes this interchange, then $sbs$ maps $(i,e)$ to $(j,e)$ and $(j,e)$
to~$(i,e)$. The interchange commutes with~$a$ and fixes each word $(x\mid x)$.

(c) If $t=0$, then $(z\mid z+y)b=(z\beta\mid z\beta+y\beta)$. This word lies in $C_B$ if and
only if $\ip{z\beta}{y'\beta}=B(y\beta,y'\beta)$ for all $y'\in Y$, using $Y\beta=Y$. The left
side equals $\ip{z}{y'}=B(y,y')$.
\end{proof}

\subsection{Normalisation}\label{ssec:gauge}
For $T\subseteq\{1,\dots,36\}$ let $s_T$ interchange $(i,0)$ and $(i,1)$ for each $i\in T$. It
commutes with~$a$. Define the symmetric form
\[
D_T(y,y')=|y\cap y'\cap T|\bmod 2\qquad(y,y'\in Y).
\]

\begin{lemma}\label{lem:gauge}
Let $Y$ be self-dual and $B$ a bilinear form on~$Y$. In (b) and~(c), let $\beta\in\Aut(Y)$ be a
fixed-point-free involution and $b(i,e)=(\beta(i),e)$.
\begin{enumerate}
\item[(a)] $C_Bs_T=C_{B+D_T}$. Moreover $D_T(y,y)=D_T(y,\mathbf 1)$, so $B$
satisfies~\eqref{eq:diag} if and only if $B+D_T$ does.
\item[(b)] If $T$ is a union of $\beta$-orbits, then $s_Tbs_T=b$. If $T$ contains exactly one
element of each $\beta$-orbit, then $s_Tbs_T=ab$. In both cases $D_T$ is $\beta$-invariant.
\item[(c)] Let $G$ be the span of the forms $D_T$ for the sets $T$ in~(b). For $D\in G$ there
is a permutation $s$ that commutes with~$a$ and normalises $V=\langle a,b\rangle$ such that
$C_{B+D}=C_Bs$. In particular, $C_B$ is a doubly-even self-dual $[72,36,16]$ code with
$V\le\Aut(C_B)$ if and only if $C_{B+D}$ is.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a pair $i\in T$, $s_T$ replaces $(z_i,z_i+y_i)$ by $(z_i+y_i,z_i)$. Hence
$(z\mid z+y)s_T=(z'\mid z'+y)$ with $z'=z+(y\cap T)$, and
$\ip{z'}{y'}=B(y,y')+|y\cap T\cap y'|$. The second claim holds because
$D_T(y,y)=|y\cap T|=D_T(y,\mathbf 1)$.

(b) We have $s_Tbs_T(i,e)=(\beta(i),e+[i\in T]+[\beta(i)\in T])$. The sum $[i\in T]+[\beta(i)\in
T]$ is $0$ for all~$i$ in the first case and $1$ for all~$i$ in the second. Moreover
$D_T(y\beta,y'\beta)=|y\cap y'\cap\beta(T)|$. In the first case $\beta(T)=T$. In the second
case $\beta(T)$ is the complement of~$T$, and $|y\cap y'\cap\beta(T)|=|y\cap y'|-|y\cap y'\cap T|$
is congruent to $|y\cap y'\cap T|$ modulo~$2$ because $|y\cap y'|$ is even.

(c) Since $s_Ts_{T'}=s_{T\triangle T'}$ and $D_{T\triangle T'}=D_T+D_{T'}$, each $D\in G$ is
$D_T$ for a product $s=s_T$ of the swaps in~(b). By~(b), $s$ commutes with~$a$ and conjugates
$b$ to $b$ or~$ab$, so $s^{-1}Vs=V$. By~(a), $C_Bs=C_{B+D}$.
\end{proof}

The $18$ forms $D_R$, for $R$ a $\beta$-orbit, sum to $D_{\{1,\dots,36\}}=0$, because
$|y\cap y'|$ is even. For each instance of~\S\ref{ssec:instances} a rank computation shows that they
span a space of dimension~$17$ and that the form $D_T$ of a set~$T$ with one element in each
$\beta$-orbit lies outside this space, so $\dim G=18$.

Let $\mathcal A=\mathcal A(Y,\beta)$ be the affine space of symmetric, $\beta$-invariant
bilinear forms on~$Y$ that satisfy~\eqref{eq:diag}. By Lemma~\ref{lem:gauge} it is a union of
cosets of~$G$. Fix a basis $w_0,\dots,w_{17}$ of~$Y$, and identify $B$ with its Gram entries
$B(w_i,w_j)$, $0\le i\le j\le17$, in row-major order. Choose a basis of~$G$ in reduced echelon
form whose pivots are the earliest possible entries. The \emph{slice} $\mathcal S\subseteq\mathcal
A$ consists of the forms whose entries at these $\dim G$ pivot positions vanish. Each coset of~$G$
in~$\mathcal A$ meets $\mathcal S$ in exactly one form, and
\[
N=\dim\mathcal S=\dim\mathcal A-\dim G.
\]

\subsection{The distance condition}\label{ssec:distance}
For $y\in Y$ let $Y_y=\{x\in Y:x\cap y=\emptyset\}$ and fix a basis $x_1,\dots,x_m$ of~$Y_y$.
The \emph{syndrome} of~$B$ at~$y$ is
\[
s_y(B)=\bigl(B(y,x_1),\dots,B(y,x_m)\bigr)\in\F_2^m .
\]
Let $E_8=\{0,2\}$, $E_{10}=\{1\}$ and $E_{12}=\{0\}$, and for $|y|\in\{8,10,12\}$ let
\[
\Bad(y)=\bigl\{(\ip{e}{x_1},\dots,\ip{e}{x_m}):\ e\subseteq\{1,\dots,36\}\setminus\supp y,\ |e|\in
E_{|y|}\bigr\}.
\]

\begin{lemma}\label{lem:distance}
Assume that $Y$ has minimum weight~$8$, and let $B\in\mathcal A$. Then $C_B$ has minimum weight
at least~$16$ if and only if
$s_y(B)\notin\Bad(y)$ for every $y\in Y$ of weight $8$, $10$ or~$12$.
\end{lemma}

\begin{proof}
Let $S=\supp y$ and $z\in z_0(y)+Y$. By Lemma~\ref{lem:sdde}, $(z\mid z+y)$ has weight
$|y|+2|z\setminus S|$, divisible by~$4$, so $|z\setminus S|\equiv|y|/2\pmod2$. Since $Y$ has
minimum weight~$8$, either $y=0$ or $|y|\ge8$. For $y=0$ the nonzero words have weight $2|z|\ge16$. For $|y|\ge16$ the
weight is at least~$16$, and for $|y|=14$ it is at least~$14$ and divisible by~$4$. Let
$|y|\in\{8,10,12\}$. The weight is less than~$16$ exactly when $|z\setminus S|<(16-|y|)/2$, and
with the parity above this means $|z\setminus S|\in E_{|y|}$. As $z$ runs over $z_0(y)+Y$, its
restriction to the complement $S^c$ runs over a coset of the punctured code $Y|_{S^c}$. A vector
$e\in\F_2^{S^c}$ is orthogonal to $Y|_{S^c}$ if and only if its extension by zeros lies in
$Y^\perp=Y$, that is, in~$Y_y$. Hence $e$ lies in this coset if and only if
$\ip{e}{x_j}=\ip{z_0(y)}{x_j}=B(y,x_j)$ for $j=1,\dots,m$. So some word $(z\mid z+y)$ has weight
less than~$16$ if and only if $s_y(B)\in\Bad(y)$.
\end{proof}

For $B\in\mathcal A$ the condition at~$y\beta$, computed with the basis $x_1\beta,\dots,x_m\beta$
of $Y_{y\beta}$, coincides with the condition at~$y$, because $B(y\beta,x_j\beta)=B(y,x_j)$ and
$e\mapsto e\beta$ maps the patterns of $\Bad(y)$ to those of $\Bad(y\beta)$. One word from each
orbit $\{y,y\beta\}$ therefore suffices. We call these words the \emph{constraint words}. On the
slice, $B\mapsto s_y(B)$ is an affine map $\F_2^N\to\F_2^m$.

\subsection{Instances}\label{ssec:instances}
Let $Y_0,\dots,Y_{40}$ be the $41$ codes of~(L3), numbered from~$0$ in the order of the
database~\cite{HMdb}. An \emph{instance} is a pair $(Y_k,\beta)$ with $\beta$ a fixed-point-free involution in $\Aut(Y_k)$, taken from a fixed set
of representatives of the conjugacy classes of such involutions in $\Aut(Y_k)$. Computing these
classes for all $41$ codes gives $119$ instances. One of the $41$ codes has no fixed-point-free
involution. A solution of an instance
is a form $B\in\mathcal S(Y_k,\beta)$ with $s_y(B)\notin\Bad(y)$ for every constraint word~$y$.

\begin{proposition}\label{prop:instances}
A doubly-even self-dual $[72,36,16]$ code with a subgroup $C_2\times C_2$ of automorphisms exists
if and only if some instance has a solution.
\end{proposition}

\begin{proof}
Let $V=\langle a,b\rangle\le\Aut(C)$. Label the coordinates as in~\S\ref{ssec:model}. By
Lemma~\ref{lem:model}, $C=C_B$, where $Y$ is the contracted fixed code of~$a$. A permutation
$\pi$ of the pairs with $Y\pi=Y_k$ lifts to $(i,e)\mapsto(\pi(i),e)$. The lift commutes with~$a$
and maps $C$ to a code $C_{B'}$ over~$Y_k$. By Lemma~\ref{lem:second} we may assume
$b(i,e)=(\beta(i),e)$. For $g\in\Aut(Y_k)$, the lift of~$g$ commutes with~$a$, fixes~$Y_k$, and
replaces $\beta$ by $g^{-1}\beta g$. So $\beta$ may be taken from the fixed set of
representatives. Now $B$ lies in~$\mathcal A$ by Lemmas~\ref{lem:sdde} and~\ref{lem:second}, and
by Lemma~\ref{lem:gauge} we may replace $B$ by the form of~$\mathcal S$ in $B+G$. By
Lemma~\ref{lem:distance} this form is a solution.

Conversely, for a solution~$B$ the code $C_B$ is doubly-even and self-dual
(Lemma~\ref{lem:sdde}), has minimum weight~$16$ (Lemma~\ref{lem:distance} with the reduction to
one word per orbit $\{y,y\beta\}$ that follows it), and has the
automorphisms $a$ and~$b$ (Lemmas~\ref{lem:sdde} and~\ref{lem:second}). They generate a group
$C_2\times C_2$, since $b$ moves the pairs.
\end{proof}

For each instance we compute $\dim\mathcal A\in\{81,82,83\}$ and $N\in\{63,64,65\}$. The
value $N=63$ occurs for $106$ instances, $N=64$ for $9$ and $N=65$ for~$4$. The involution
$\beta$ makes $Y$ a module over $\F_2\langle\beta\rangle$, and $r=\dim Y(1+\beta)$ is $9$ for
$84$ instances (then $Y$ is free and $N=63$), $8$ for $31$ instances ($N=63$ or $64$) and $7$ for
$4$ instances ($N=65$). Each instance has between $5\,932$ and $6\,328$ constraint words.

\subsection{The search}\label{ssec:searches}
We decide each instance by an exhaustive search over $\mathcal S\cong\F_2^N$ that enumerates the
Gram matrix of~$B$ row by row.

\smallskip\noindent\emph{Variables and levels.}
The conditions that define $\mathcal S$ are affine equations in the $171$ Gram entries
$B(w_i,w_j)$, $i\le j$: $\beta$-invariance, \eqref{eq:diag} and the vanishing of the entries at
the pivot positions of~$G$. We bring them into reduced echelon form with pivots at the latest possible entries in
row-major order. The $N$ non-pivot entries are the variables. Each pivot entry is an affine
function of earlier variables, so the entries in row~$t$ of the Gram matrix depend only on the
variables in rows $0,\dots,t$. A variable in row~$t$ has \emph{level}~$t$, and $k_t$ denotes the
number of variables of level~$t$. The syndrome $s_y$ of a constraint word~$y$ is an affine
function of the variables, and its level is the largest level of a variable that occurs in it.

\smallskip\noindent\emph{Nodes and removal of children.}
A node at level~$t$ is an assignment of all variables of level less than~$t$. Its children are
the $2^{k_t}$ assignments $v$ of the variables of level~$t$. For a constraint word~$y$ of
level~$t$ we have $s_y=s_0+L_yv$, where $s_0$ depends on the node and $L_y$ is a fixed
$m\times k_t$ matrix. For each $\mathbf b\in\Bad(y)$, the children with $s_0+L_yv=\mathbf b$ form
either the empty set or a coset $v_0+\ker L_y$, and these children are removed. The surviving
children are nodes at level $t+1$. A node at level~$18$ satisfies every constraint and is a solution, and the program
reports it.

\smallskip\noindent\emph{Constraint sets and basis order.}
The program uses one word from each orbit $\{y,y\beta\}$ of words of weight $8$ to~$14$, with the
larger sets $\{0,1,\dots,(16-|y|)/2-1\}$ in place of~$E_{|y|}$. This gives the same solutions: by
Lemma~\ref{lem:sdde}(c) the coset in the proof of Lemma~\ref{lem:distance} contains only vectors $e$
with $|e|\equiv|y|/2\pmod 2$, so the additional patterns never match the syndrome of a form
in~$\mathcal S$. In particular, the words of weight~$14$ never remove a child. The order of the basis
$w_0,\dots,w_{17}$ affects only the running time.

\begin{proposition}\label{prop:klein}
The automorphism group of a binary doubly-even self-dual $[72,36,16]$ code has no subgroup
isomorphic to $C_2\times C_2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:instances} it suffices that no instance has a solution, and the search
of~\S\ref{ssec:searches} finds none in any of the $119$ instances.
\end{proof}

\section{Automorphisms of order 3}\label{sec:three}

In this section $\sigma\in\Aut(C)$ has order~$3$. By Conway and Pless~\cite{CP82} and
Bouyuklieva~\cite{Bou04} (see also \cite[Sect.~III]{FN12} and
\cite[Prop.~6.1]{Bor15}), $\sigma$ has $24$ cycles of length~$3$ and no fixed points. For extremal
binary self-dual codes of length at least~$72$, Bouyuklieva, Russeva and Karatash~\cite{BRK17} show
that an automorphism of order~$3$ with $c$ cycles of length~$3$ and $f$ fixed points satisfies
$c\ge f$. Bonnecaze,
Bracco, Dougherty, Nochefranca and Sol\'e~\cite{BBDNS03} derive necessary conditions for the
existence of a cubic $[72,36,16]$ Type~II code. Yorgov~\cite{Yor16} announced in a talk abstract
that the Hermitian code~$E$ of \S\ref{ssec:three-decomp} has no generator matrix with entries
in~$\{0,1\}$, a partial result that Theorem~\ref{thm:B} supersedes.

\subsection{Decomposition}\label{ssec:three-decomp}
We label the coordinates $(i,j)$ with $1\le i\le24$ and $j\in\mathbb Z/3$ so that
$\sigma(i,j)=(i,j+1)$. We identify $\F_2^3$ with $\F_2[x]/(x^3-1)$, so that $\sigma$ acts on each
cycle as multiplication by~$x$. The words of even weight form the ideal generated by $1+x$. With
identity element $x+x^2$ this ideal is a field with four elements, and multiplication by~$x$ acts on it
as multiplication by its element $x^2+1$, a root of $y^2+y+1$. We write
$\F_4=\{0,1,\omega,\bar\omega\}$ with $\bar\omega=\omega^2=\omega+1$ and identify $\F_4$ with
the even-weight words of length~$3$ by
\[
\psi(1)=(0,1,1),\qquad\psi(\omega)=(1,0,1),\qquad\psi(\bar\omega)=(1,1,0).
\]
Then multiplication by~$\omega$ is the action of~$\sigma$, and $|\psi(y)|=2$ for $y\ne0$. For
$u,v\in\F_4$ we have $\ip{\psi(u)}{\psi(v)}=\operatorname{Tr}(u\bar v)$, where
$\operatorname{Tr}(y)=y+y^2$ and $\bar v=v^2$: both sides equal~$1$ exactly when $u$ and~$v$ are
nonzero and distinct.

Let $F=\{c\in C:c\sigma=c\}$ and let $E(\sigma)$ be the set of words of~$C$ with even weight on
each cycle. Then $C=F\oplus E(\sigma)$ \cite{Huf82,Yor83} (see also \cite[Sect.~2]{BDN13}). The
words of~$F$ are constant on cycles. We write $F=\{g^{(3)}:g\in G\}$, where $g^{(3)}$ repeats $g_i$
on the $i$-th cycle. By~\cite[Lemma~3.1]{FN12}, $G\le\F_2^{24}$ is equivalent to the extended Golay
code. We call the words of weight $8$ and~$12$ of~$G$ octads and dodecads. Moreover
$E(\sigma)=\varphi(E)$, where $\varphi$ applies $\psi$ on each cycle and $E\le\F_4^{24}$ is
$\F_4$-linear. Since $\ip{\varphi(x)}{\varphi(y)}=\operatorname{Tr}\bigl(\sum_ix_i\bar y_i\bigr)$
and $E(\sigma)$ has dimension~$24$ over~$\F_2$, the code $E$ is a Hermitian self-dual $[24,12]$ code
\cite{Huf82}. Its weights are even, because $\sum_ix_i\bar x_i\equiv\operatorname{wt}(x)\pmod2$.
Since $|\varphi(e)|=2\operatorname{wt}(e)$, the minimum distance of~$E$ is at least~$8$. A
Hermitian self-dual code of length~$24$ has minimum distance at most $2\lfloor24/6\rfloor+2=10$
\cite{MOSW78}, and a Hermitian self-dual $[24,12,10]$ code does not exist~\cite{LP90}. So $E$ has
minimum distance~$8$.

\subsection{The distance condition}\label{ssec:three-red}

\begin{lemma}\label{lem:three-weight}
For $g\in G$ and $e\in E$ with support~$S$,
\[
|g^{(3)}+\varphi(e)|=3|g|+2|S|-4|g\cap S|.
\]
\end{lemma}

\begin{proof}
On the $i$-th cycle the word $g^{(3)}+\varphi(e)$ has weight $0$, $2$, $3$ or~$1$ according as
$(g_i,e_i)$ is $(0,0)$, $(0,\ne0)$, $(1,0)$ or $(1,\ne0)$. The sum over the cycles is
$3|g\setminus S|+2|S\setminus g|+|g\cap S|$.
\end{proof}

\begin{lemma}\label{lem:three-dist}
Let $G\le\F_2^{24}$ be equivalent to the extended Golay code, let $E\le\F_4^{24}$ be a Hermitian
self-dual code of minimum distance~$8$, and let $C=\{g^{(3)}:g\in G\}\oplus\varphi(E)$. Then $C$
has minimum weight at least~$16$ if and only if the following hold.
\begin{enumerate}
\item[(W8)] Every support of a word of weight~$8$ of~$E$ meets every octad in at most $6$ points.
\item[(W10)] No support of a word of weight~$10$ of~$E$ contains an octad.
\item[(W12)] No support of a word of weight~$12$ of~$E$ is a dodecad.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g\in G$ and $e\in E$, not both zero, and put $w=\operatorname{wt}(e)$ and $t=|g\cap\supp e|$.
If $e=0$, the weight is $3|g|\ge24$. If $g=0$, it is $2w\ge16$. Otherwise $|g|\in\{8,12,16,24\}$,
$w$ is even with $8\le w\le24$, and by Lemma~\ref{lem:three-weight} the weight is at least~$16$ if
and only if $4t\le3|g|+2w-16$. For $|g|=8$ this reads $t\le2+w/2$. It fails only for $w=8$, $t\ge7$
and for $w=10$, $t=8$, which are the cases excluded by (W8) and~(W10). For $|g|=12$ it reads
$t\le5+w/2$, and since $t\le\min(12,w)$ it fails only for $w=12$, $t=12$, which (W12) excludes. For
$|g|=16$ it reads $t\le8+w/2$, which holds because $t\le\min(16,w)$. For $|g|=24$ the weight is
$72-2w\ge24$.
\end{proof}

For a Hermitian self-dual $[24,12,8]$ code~$E$ on a coordinate set~$X$, an $8$-subset of~$X$ is
\emph{forbidden} if it meets the support of a word of weight~$8$ in at least $7$ points or lies in
the support of a word of weight~$10$. A $12$-subset is forbidden if it is the support of a word of
weight~$12$. A \emph{Golay code on~$X$} is the image of the extended Golay code under a bijection
from its $24$ points onto~$X$. It is \emph{valid for~$E$} if none of its octads and none of its
dodecads is forbidden. Two codes over~$\F_4$ are \emph{monomially equivalent} if one is mapped onto
the other by a permutation of the coordinates followed by multiplication of the coordinates by
nonzero scalars. \emph{Conjugation} applies $y\mapsto\bar y$ to every entry.

\begin{proposition}\label{prop:three}
A doubly-even self-dual $[72,36,16]$ code with an automorphism of order~$3$ exists if and only if
some Hermitian self-dual $[24,12,8]$ code over~$\F_4$ has a valid Golay code on its coordinates.
Whether such a Golay code exists depends only on the class of the code under monomial equivalence and
conjugation.
\end{proposition}

\begin{proof}
If $\sigma\in\Aut(C)$ has order~$3$, then $E$ is a Hermitian self-dual $[24,12,8]$ code and the
labelled code~$G$ is valid for~$E$ by Lemma~\ref{lem:three-dist}. Conversely, let $E$ and a valid
Golay code~$G$ on its coordinates be given, and put $C=\{g^{(3)}:g\in G\}\oplus\varphi(E)$. Then
$C$ has dimension $12+24=36$. Two tripled words are orthogonal because $3|g\cap g'|$ is even. A
tripled word is orthogonal to $\varphi(E)$ because $\psi(y)$ has even weight. The code $\varphi(E)$ is
self-orthogonal by the trace identity. So $C$ is self-dual. Its generators $g^{(3)}$ and $\varphi(e)$
have weights $3|g|$ and $2\operatorname{wt}(e)$, both divisible by~$4$, so $C$ is doubly-even. It is
invariant under~$\sigma$, and it has minimum weight~$16$ by Lemma~\ref{lem:three-dist}. A monomial
map moves supports by its permutation and conjugation fixes them, so the forbidden sets of an
equivalent code are the images of those of~$E$.
\end{proof}

\subsection{The labelling tests}\label{ssec:label}
By Proposition~\ref{prop:three} and Theorem~\ref{thm:C} (Section~\ref{sec:class}), Theorem~\ref{thm:B}
amounts to a finite statement: none of the $13\,485\,816$ classes has a valid Golay code. We test each class by an exact
search that uses only the forbidden sets of~$E$ and standard properties of the extended Golay
code~$G_{24}$ and its automorphism group~$M_{24}$. The nonzero weights of~$G_{24}$ are
$8$, $12$, $16$ and~$24$, and every $5$-set of points lies in exactly one octad
\cite[Thm.~11 and Tables~10.1--10.2]{Con99a}. Since the sum of two distinct words again has one of
these weights, two distinct octads meet in $0$, $2$ or $4$ points, and an octad and a dodecad meet
in $2$, $4$ or~$6$ points. The group $M_{24}$ is $5$-transitive of order
$244\,823\,040=24\cdot23\cdot22\cdot21\cdot20\cdot48$ \cite[Thms.~5 and~10]{Con99a}. The stabiliser
of an octad~$O$ induces the alternating group on~$O$, and the pointwise stabiliser of~$O$ is
elementary abelian of order~$16$ and acts regularly on the complement of~$O$
\cite[Thm.~10]{Con99a}, \cite[Sect.~10]{Con99b}. On the reference code used by the search, the
order of~$M_{24}$, the order~$48$ of the pointwise stabiliser of five points of an octad, its action
on the other three points, and the regularity of the pointwise stabiliser of the octad were also
confirmed by computer. A Golay code on~$X$ is $\pi(G_{24})$ for a bijection~$\pi$ from the
points of~$G_{24}$ to~$X$, and $\pi$ and $\pi'$ give the same code if and only if $\pi'=\pi m$ with
$m\in M_{24}$.

We also use the octads disjoint from a given octad~$R$. The only words of~$G_{24}$ supported in~$R$
are $0$ and~$R$, so the restriction of~$G_{24}$ to~$R$ has dimension~$7$, and the words of~$G_{24}$
that vanish on~$R$ form a $5$-dimensional code~$D$ supported on the complement of~$R$. Its weights are
$0$, $8$ and~$16$, and it contains the word~$j$ whose support is the complement of~$R$. In a generator matrix of~$D$ with first
row~$j$, the columns of the other four rows are $16$ vectors of~$\F_2^4$. Every nonzero linear form
takes the value~$1$ on exactly $8$ of them, since the corresponding word of~$D$ is neither $0$
nor~$j$. So the multiplicities of the columns have vanishing Fourier coefficients away from~$0$, and
the columns are the $16$ vectors of~$\F_2^4$, each once. The $30$ words of weight~$8$ of~$D$, which are the octads disjoint from~$R$, are then the
affine hyperplanes of the affine space $\mathrm{AG}(4,2)$ on the complement of~$R$
(compare~\cite[Sect.~10]{Con99b} and~\cite[Sect.~5]{MS77ch20}).

\smallskip\noindent\emph{Point placement.}
Fix an octad $O_0$ of $G_{24}$ with points $p_1<\dots<p_8$, a point $q_1\notin O_0$, and five
coordinates $c_1<\dots<c_5$ of~$E$.

\begin{lemma}\label{lem:nf}
Every Golay code on the coordinates of~$E$ is $\pi(G_{24})$ for exactly one bijection~$\pi$ with
\begin{enumerate}
\item[(N1)] $\pi(p_i)=c_i$ for $i=1,\dots,5$,
\item[(N2)] $\pi(p_6)<\pi(p_7)$ and $\pi(p_6)<\pi(p_8)$,
\item[(N3)] $\pi(q_1)$ is the smallest coordinate outside $\pi(O_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $H$ be the pointwise stabiliser of $p_1,\dots,p_5$ in~$M_{24}$. It has order~$48$ and fixes
$O_0$, the unique octad through these points. The alternating group on~$O_0$ contains exactly three
permutations that fix $p_1,\dots,p_5$, the rotations of $p_6,p_7,p_8$, so $H$ acts on these three
points by rotations. The kernel~$K$ of this action is the pointwise stabiliser of~$O_0$, of
order~$16$, so $H$ induces all three rotations. Given~$\pi$, choose $m_1\in
M_{24}$ with $\pi m_1(p_i)=c_i$ for $i\le5$, by $5$-transitivity. The elements of $\pi m_1H$
satisfy~(N1), and they permute the three values at $p_6,p_7,p_8$ cyclically. So exactly one coset
$\pi m_1h_0K$ satisfies~(N2). On this coset the value at~$q_1$ runs once through the coordinates
outside $\pi m_1(O_0)$, the common image of~$O_0$ under the elements of $\pi m_1H$, because $K$ is
regular on the complement of~$O_0$. So exactly one element also
satisfies~(N3). If $\pi$ and $\pi m$ both satisfy (N1)--(N3), then $m\in H$ by~(N1), $m\in K$
by~(N2), and $m=1$ by~(N3).
\end{proof}

The search places the points of $G_{24}$ in a fixed order: $p_1,\dots,p_8$ as in (N1)
and~(N2), then the eight points of an octad~$Q$ disjoint from~$O_0$, starting with~$q_1$ as
in~(N3), and then the eight points of the complement~$O^*$ of $O_0\cup Q$, which is an octad because
the sum of the all-one word, $O_0$ and~$Q$ has weight~$8$. After
each step, a coordinate is removed from the candidates of an unplaced point when some octad or
dodecad, with all its other points placed, would receive a forbidden image. Forward checking of this
kind removes no valid labelling. The octads inside $O_0\cup Q$ are the $30$ octads disjoint
from~$O^*$, namely $O_0$, $Q$ and $28$ octads that meet each of them in four points. By the
intersection numbers above, no dodecad lies inside $O_0\cup Q$, and no octad or dodecad has exactly
one point in~$O^*$. So the placement of~$Q$ tests exactly these $30$ octads, and the points
of~$O^*$ start with all free coordinates as candidates. A complete bijection that passes all tests is
a valid Golay code, and by Lemma~\ref{lem:nf} each valid Golay code is found exactly once.

\subsection{Results}\label{ssec:three-res}
The point-placement search decided each of the $13\,485\,816$ classes exactly once, visited
$4.37\times10^{14}$ nodes in total and found no valid Golay code.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By Proposition~\ref{prop:three} and Theorem~\ref{thm:C} it suffices that none of the
$13\,485\,816$ classes has a valid Golay code, and this is the outcome of the point-placement search
of~\S\ref{ssec:three-res}.
\end{proof}

\section{Hermitian self-dual $[24,12,8]$ codes over~$\F_4$}\label{sec:class}
Hermitian self-dual codes over~$\F_4$ are classified up to length~$20$
\cite{MOSW78,CPS79,HLMT10,HM11}, and the extremal ones of length~$22$ are known~\cite{HM11}
(see~\cite{Har24}). Theorem~\ref{thm:C} classifies the
codes of length~$24$ with minimum distance~$8$, the largest possible (\S\ref{ssec:three-decomp}). We describe the
method, which builds each code from one of its words of weight~$8$. Monomial equivalence and
conjugation are as in~\S\ref{ssec:three-red}.

Let $E$ be a Hermitian self-dual $[24,12,8]$ code and $e_1\in E$ a word of weight~$8$ with
support~$S_1$. After scaling coordinates, $e_1$ is the all-one word~$\mathbf 1$ on~$S_1$. Let $B$
be the complement of~$S_1$. The shortened code $E_B=\{e|_B:e\in E,\ e|_{S_1}=0\}$ is a Hermitian
self-orthogonal $[16,5,{\ge}8]$ code. The restriction of~$E$ to~$S_1$ is $\mathbf 1^\perp$, and the
restriction to~$B$ is~$E_B^\perp$. The map $e\mapsto(e|_{S_1}+\langle\mathbf 1\rangle,\
e|_B+E_B)$ sends $E$ onto the graph of a linear isometry~$\theta$ between the six-dimensional spaces
$\mathbf 1^\perp/\langle\mathbf 1\rangle$ and $E_B^\perp/E_B$, with their induced Hermitian forms,
and $E$ is the full preimage of this graph. Conversely, each such isometry~$\theta$ defines a Hermitian
self-dual code. It has minimum distance at least~$8$ if and only if, for every nonzero class~$\bar u$
of $\mathbf 1^\perp/\langle\mathbf 1\rangle$, the minimum weights of the coset $\bar u$ in~$\F_4^8$
and of the coset $\theta(\bar u)$ in~$\F_4^{16}$ add up to at least~$8$.

The classification program proceeds in two stages.
\begin{enumerate}
\item[(i)] The classes of Hermitian self-orthogonal $[16,k+1,{\ge}8]$ codes are obtained from those
of dimension~$k$ by adding one vector, one from each orbit of the automorphism group on the possible
extensions. Up to monomial equivalence and conjugation there are $30$, $393$, $9\,519$ and $45\,775$
classes of dimension $2$, $3$, $4$ and~$5$.
\item[(ii)] For each code~$E_B$ of dimension~$5$, the isometries~$\theta$ are enumerated up to the
group $S_8\times\F_4^\times$ acting on~$S_1$, subject to the Gram conditions and the minimum-weight
condition above. The program lists the images of the classes of the vectors
$\epsilon_i+\epsilon_8$ ($i=1,\dots,7$), where $\epsilon_1,\dots,\epsilon_8$ are the unit vectors
on~$S_1$, in increasing order and tests canonicity at the leaves. A code~$E$ obtained in this
way is kept only if $e_1$ is a canonical word of weight~$8$ of~$E$. A word is canonical if the
multiset of intersection sizes of its support with the other supports of weight~$8$ has the largest
value of a fixed hash, with ties broken by a canonical labelling. This rule is invariant under
monomial maps, and the labelling is chosen so that the rule is also invariant under conjugation.
Duplicates are removed with a canonical form under monomial equivalence, computed with
nauty~\cite{MP14} from a graph with three vertices per coordinate, for the scalings, and one vertex
per word of a spanning set of codewords that is invariant under monomial maps. The class key of~$E$
is the smaller of the canonical forms of $E$ and of its conjugate.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The program produces $13\,485\,816$ classes up to monomial equivalence and conjugation. Of these
classes, $46\,701$ are self-conjugate, and each of the other
$13\,439\,115$ splits into two classes up to monomial equivalence. So the list gives
$46\,701+2\cdot13\,439\,115=26\,924\,931$ classes up to monomial equivalence. It remains to show
that the list has no repetitions and contains every class, for which we use the five facts below,
each of which rests on a computation.
\begin{enumerate}
\item[(1)] Every listed code is a Hermitian self-dual $[24,12,8]$ code, with $A_8$ as listed.
\item[(2)] An invariant of the supports of the words of weight~$8$, obtained by two rounds of colour
refinement and invariant under monomial maps and conjugation, takes $13\,485\,816$ distinct values on
the list. So no two listed codes are equivalent.
\item[(3)] The listed orders of the monomial automorphism groups and the self-conjugacy flags are
correct. Two programs that share no code with the classification programs apart from nauty
recomputed both. For $13\,372\,811$ codes a discrete colouring of the coordinates and a connected
hypergraph of supports force every monomial automorphism to be a scalar and every monomial map from
the conjugate of~$E$ onto~$E$ to be diagonal, and the first program decides directly whether such a
diagonal map exists. For the other $113\,005$ codes the second program computes the order with nauty
and decides self-conjugacy by comparing canonical forms of $E$ and of its conjugate.
\item[(4)] Stage~(i) is complete. In each dimension the classes produced by stage~(i) have distinct
class keys, so no two of them are equivalent. Counting pairs of a code of dimension $k+1$ and one of its subcodes
of dimension~$k$ gives
\[
\sum_{D'}\frac{(4^{k+1}-1)/3}{|\Aut_{\mathrm{Mon}}(D')|}=\sum_{D}\frac{\operatorname{ext}(D)}
{|\Aut_{\mathrm{Mon}}(D)|},
\]
where $D'$ and $D$ run over the classes up to monomial equivalence of dimension $k+1$ and~$k$, and
$\operatorname{ext}(D)$ is the number of Hermitian self-orthogonal $[16,k+1,{\ge}8]$ codes that
contain~$D$, counted directly
from the cosets of~$D$ in~$D^\perp$. The identity holds exactly for $k=0,\dots,4$. Both sides are
sums of positive terms, so by induction on~$k$ no class is missing at any dimension.
\item[(5)] Counting pairs consisting of a code and one of its words of weight~$8$ up to scalars, once
from the codes and once from the isometries, gives
\[
\sum_E\frac{A_8(E)/3}{|\Aut_{\mathrm{Mon}}(E)|}
=\sum_{E_B}\frac{N(E_B)}{|S_8\times\F_4^\times|\,|\Aut_{\mathrm{Mon}}(E_B)|},
\]
where the sums run over all classes up to monomial equivalence and $N(E_B)$ is the number of
isometries~$\theta$ over~$E_B$ that give minimum distance~$8$. Before the acceptance test, the
program counts the orbits of $S_8\times\F_4^\times$ on these isometries. This group acts faithfully
on $\mathbf 1^\perp/\langle\mathbf 1\rangle$, already on the classes of the vectors $\epsilon_i+\epsilon_j$, and
hence freely on the isometries, so $N(E_B)$ is $120\,960$ times the number of orbits. The second
program of Section~\ref{sec:verification} obtained the same counts with its own enumeration. The right side,
computed from these counts, equals $526\,493\,209\,678\,523/322\,560$.
\end{enumerate}
By (1)--(3), the left side of~(5), evaluated over the list, is a sum of distinct terms of the full
sum, and it also equals $526\,493\,209\,678\,523/322\,560$. By (4) and~(5) the right side is the
full sum. All terms are positive, so the list contains every class.
\end{proof}

Write $A_8=9\beta$ \cite[Fact~5.1]{AH23}. Table~\ref{tab:beta} gives the number of classes for each value of~$\beta$ and
for each order of the monomial automorphism group. These orders include the three scalar
multiples of the identity. The largest group belongs to $G_{24}\otimes\F_4$, the code spanned over
$\F_4$ by the extended Golay code, with $\beta=253$ and $|\Aut_{\mathrm{Mon}}|=3|M_{24}|$.

\begin{table}[ht]
\caption{Classes of Hermitian self-dual $[24,12,8]$ codes over~$\F_4$ up to monomial equivalence
and conjugation, by $\beta=A_8/9$ (left) and by the order of the monomial automorphism group
(right). Both columns sum to $13\,485\,816$.}\label{tab:beta}
\centering\footnotesize
\begin{tabular}[t]{@{}rr@{\qquad}rr@{}}\toprule
$\beta$ & classes & $\beta$ & classes\\\midrule
57 & 951\,871 & 85 & 3\,002\\
58 & 4\,446\,371 & 88 & 2\,068\\
60 & 2\,683\,915 & 93 & 442\\
61 & 2\,096\,124 & 94 & 55\\
64 & 1\,901\,498 & 96 & 69\\
66 & 579\,753 & 100 & 61\\
69 & 237\,562 & 106 & 26\\
70 & 382\,142 & 109 & 3\\
73 & 91\,586 & 114 & 2\\
76 & 59\,338 & 121 & 5\\
78 & 40\,308 & 133 & 1\\
82 & 7\,955 & 138 & 1\\
84 & 1\,656 & 157 & 1\\
 & & 253 & 1\\\bottomrule
\end{tabular}
\qquad
\begin{tabular}[t]{@{}rr@{\quad}rr@{\quad}rr@{}}\toprule
$|\Aut|$ & classes & $|\Aut|$ & classes & $|\Aut|$ & classes\\\midrule
3 & 13\,416\,367 & 63 & 1 & 576 & 5\\
6 & 65\,586 & 66 & 1 & 648 & 2\\
9 & 423 & 72 & 18 & 720 & 1\\
12 & 2\,663 & 96 & 26 & 864 & 1\\
18 & 198 & 108 & 5 & 1\,008 & 1\\
24 & 303 & 120 & 1 & 1\,152 & 1\\
27 & 1 & 144 & 14 & 1\,512 & 1\\
30 & 3 & 180 & 1 & 1\,728 & 1\\
36 & 65 & 192 & 10 & 3\,456 & 1\\
42 & 1 & 216 & 1 & 4\,320 & 1\\
48 & 84 & 288 & 8 & 8\,640 & 1\\
54 & 2 & 324 & 1 & 9\,216 & 1\\
60 & 2 & 384 & 9 & 11\,520 & 1\\
 & & 432 & 1 & 27\,648 & 1\\
 & & & & 362\,880 & 1\\
 & & & & 734\,469\,120 & 1\\\bottomrule
\end{tabular}
\end{table}
\section{Automorphisms of order 2}\label{sec:two}

In this section $a\in\Aut(C)$ is a fixed-point-free involution. Structural results for this case are
in~\cite{AHT25}. We keep the notation of
Section~\ref{sec:klein}: the coordinates are labelled as in~\S\ref{ssec:model}, $Y$ is the
contracted fixed code of~$a$, and $C=C_B$ for a unique bilinear form~$B$ on~$Y$
(Lemma~\ref{lem:model}). By~(L2) and~(L3) the code~$Y$ is equivalent to one of the codes
$Y_0,\dots,Y_{40}$ of~\S\ref{ssec:instances}. The numbers of words of weight $8$, $10$ and~$12$,
which we computed for each code, are $225$, $2\,016$ and~$9\,555$ for $25$ of these codes and $289$,
$1\,632$ and $10\,387$ for the other~$16$.

\subsection{The model}\label{ssec:two-model}
Let $\mathcal A_0=\mathcal A_0(Y)$ be the affine space of symmetric bilinear forms on~$Y$ that
satisfy~\eqref{eq:diag}, and let $G_0$ be the span of the forms~$D_T$ of~\S\ref{ssec:gauge} for all
$T\subseteq\{1,\dots,36\}$. By Lemma~\ref{lem:gauge}(a), $C_{B+D_T}=C_Bs_T$, where $s_T$ commutes
with~$a$, and $\mathcal A_0$ is a union of cosets of~$G_0$. The proof of Lemma~\ref{lem:distance}
uses only that $B$ is symmetric and satisfies~\eqref{eq:diag}, so the lemma holds for every
$B\in\mathcal A_0$.

\begin{lemma}\label{lem:two-dim}
Let $Y$ be one of the codes $Y_k$.
\begin{enumerate}
\item[(a)] $\dim\mathcal A_0=154$ and $\dim G_0=35$, so the cosets of~$G_0$ in~$\mathcal A_0$ form
an affine space of dimension~$119$.
\item[(b)] For $y\in Y$ the syndrome $s_y(B)$ depends only on the coset $B+G_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose a basis of~$Y$ that contains~$\mathbf 1$. A symmetric form has $171$ independent Gram
entries. For $y=\mathbf 1$ condition~\eqref{eq:diag} reads
$B(\mathbf 1,\mathbf 1)\equiv18+B(\mathbf 1,\mathbf 1)$, which holds for every~$B$. For each of the
other $17$ basis vectors it expresses the diagonal entry by an off-diagonal one. So
$\dim\mathcal A_0=171-17=154$. The map $T\mapsto D_T$ is linear, and its kernel contains $\emptyset$
and $\{1,\dots,36\}$, because $|y\cap y'|$ is even for $y,y'\in Y$. For each code~$Y_k$ a rank
computation shows that the kernel consists of these two sets, so $\dim G_0=35$.

(b) For $x\in Y_y$ we have $D_T(y,x)=|y\cap x\cap T|=0$, since $x\cap y=\emptyset$.
\end{proof}

We use the parametrisation of~\S\ref{ssec:gauge} with $G_0$ in place of~$G$ and without~$\beta$.
Fix a basis $w_0,\dots,w_{17}$ of~$Y$, choose a basis of~$G_0$ in reduced echelon form whose pivots
are the earliest possible Gram entries, and let $\mathcal S_0$ be the set of forms in~$\mathcal A_0$
whose entries at these $35$ pivot positions vanish. Each coset of~$G_0$ in~$\mathcal A_0$ meets
$\mathcal S_0$ in exactly one form, so $\mathcal S_0$ is an affine space of dimension~$119$. The
\emph{constraint words} are now all words of~$Y$ of weight $8$, $10$ or~$12$, so there are
$11\,796$ or $12\,308$ of them. A \emph{solution}
for~$Y$ is a form $B\in\mathcal S_0(Y)$ with $s_y(B)\notin\Bad(y)$ for every constraint word~$y$. By
Lemma~\ref{lem:two-dim}(b), a form $B\in\mathcal A_0$ satisfies these conditions if and only if the
form of~$\mathcal S_0$ in $B+G_0$ does. We then call $B+G_0$ a \emph{solution class}.

\begin{proposition}\label{prop:two}
Let $0\le k\le40$. A doubly-even self-dual $[72,36,16]$ code with a fixed-point-free involution
whose contracted fixed code is equivalent to~$Y_k$ exists if and only if $Y_k$ has a solution.
\end{proposition}

\begin{proof}
As in the proof of Proposition~\ref{prop:instances}, without~$b$ and with $G_0$ in place of~$G$: after
a relabelling that commutes with~$a$, the code is $C_{B'}$ for a form $B'\in\mathcal A_0(Y_k)$, which
may be replaced by the form of~$\mathcal S_0$ in $B'+G_0$, and this form is a solution.

Conversely, for a solution~$B$ the code $C_B$ is doubly-even and self-dual
(Lemma~\ref{lem:sdde}), has minimum weight~$16$ (Lemma~\ref{lem:distance}), and has the
fixed-point-free automorphism~$a$ with contracted fixed code~$Y_k$ (Lemma~\ref{lem:sdde}(d)).
\end{proof}

\subsection{The search}\label{ssec:two-search}
We decide each code by an exhaustive search over $\mathcal S_0$ with the level-wise algorithm
of~\S\ref{ssec:searches}. The conditions that define~$\mathcal S_0$ are now symmetry,
\eqref{eq:diag} and the vanishing of the entries at the pivot positions of~$G_0$, so there are $119$
variables. For the constraint words the program uses the larger sets $\{0,1,\dots,(16-|y|)/2-1\}$ in
place of~$E_{|y|}$, which give the same solutions, and it does not use the words of weight~$14$, which
never remove a child (\S\ref{ssec:searches}).

\smallskip\noindent\emph{Symmetry.}
Let $\Gamma=\Aut(Y)$. For $g\in\Gamma$ and a bilinear form~$B$ on~$Y$ put
$B^g(x,x')=B(xg,x'g)$. As in the proof of Lemma~\ref{lem:second}(c), the lift
$(i,e)\mapsto(g(i),e)$ of~$g$ commutes with~$a$ and maps $C_{B^g}$ onto~$C_B$. Moreover
$B^g\in\mathcal A_0$ for $B\in\mathcal A_0$, and $D_T^g=D_{Tg^{-1}}$, so $B\mapsto B^g$ permutes
the cosets of~$G_0$ in~$\mathcal A_0$. For a word~$w$ the map $x\mapsto xg$ maps $Y_w$ onto
$Y_{wg}$. Hence there is an invertible matrix~$T_{g,w}$, independent of~$B$, with
\[
s_w(B^g)=T_{g,w}\,s_{wg}(B),
\]
and $T_{g,w}$ maps $\Bad(wg)$ onto $\Bad(w)$. Since $g$ permutes the constraint words, $B\mapsto
B^g$ permutes the solution classes. We choose \emph{key words} $k_0,\dots,k_{r-1}$ among the
constraint words and put
\[
K(B)=\bigl(s_{k_0}(B),\dots,s_{k_{r-1}}(B)\bigr),
\]
with each syndrome read as a binary integer and the tuples compared lexicographically. By
Lemma~\ref{lem:two-dim}(b), $K(B)$ depends only on the coset $B+G_0$.

\begin{lemma}\label{lem:lts}
Suppose that, apart from the children that violate a constraint word, the search removes a node only
if there is $g\in\Gamma$ with $K(B^g)<K(B)$ for every form $B\in\mathcal S_0$ that extends the node.
If $Y$ has a solution, then the search reports one.
\end{lemma}

\begin{proof}
The group~$\Gamma$ permutes the finitely many solution classes. Let $O$ be an orbit, and let
$B^*\in\mathcal S_0$ be a solution whose class lies in~$O$ and for which $K(B^*)$ is minimal. The
nodes on the path of~$B^*$ are its restrictions to the variables of level less than~$t$, for
$t=0,\dots,18$, and none of them is removed as a child that violates a constraint word. Suppose that
one of them is removed with some~$g$. Then $K((B^*)^g)<K(B^*)$. The class of $(B^*)^g$ lies in~$O$,
and its form in~$\mathcal S_0$ is a solution with key $K((B^*)^g)$, which contradicts the choice
of~$B^*$. So the search reaches the node of~$B^*$ at level~$18$ and reports it.
\end{proof}

The program uses two tests of this kind: the first compares $K(B^g)$ with $K(B)$ component by
component while both components are determined by the node, and removes the node if the first
difference has $K(B^g)<K(B)$. For the first component it computes $s_{k_0g}(B)$ only once for each
coset $\Gamma_0g$ of the stabiliser~$\Gamma_0$ of~$k_0$ in~$\Gamma$, takes from a precomputed table
the smallest of the values $s_{k_0}(B^h)=T_{h,k_0}\,s_{k_0g}(B)$ for $h\in\Gamma_0g$, removes the node
if this value is smaller than~$s_{k_0}(B)$, and compares the later components only for the~$h$ with
$s_{k_0}(B^h)=s_{k_0}(B)$. The second test is used for the codes $Y_0$, $Y_{12}$,
$Y_{14}$, $Y_{15}$, $Y_{19}$, $Y_{20}$, $Y_{26}$ and~$Y_{32}$. Once the node determines
$s_{k_0}(B)$, it compares $s_{k_0}(B^g)$ with $s_{k_0}(B)$ bit by bit, starting with the most
significant bit, up to the first bit of $s_{k_0}(B^g)$ that the node does not determine. It removes
the node if these leading bits of $s_{k_0}(B^g)$ are smaller than those of $s_{k_0}(B)$. It can
therefore remove a node at a lower level than the first test. Both tests remove a node only under
the condition of Lemma~\ref{lem:lts}.

\subsection{Results}\label{ssec:two-res}
Table~\ref{tab:two} lists the searches. Every search ran to completion and
reported no solution.

\begin{table}[ht]
\caption{The searches of Theorem~\ref{thm:D}. For each code~$Y_k$: the order of~$\Aut(Y_k)$ and the
number of nodes of the search. No search reports a solution.}\label{tab:two}
\centering\scriptsize
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}\toprule
$k$ & $|\Aut(Y_k)|$ & nodes & $k$ & $|\Aut(Y_k)|$ & nodes\\\midrule
0 & $48$ & $1.48\times10^{15}$ & 21 & $240$ & $6.33\times10^{13}$\\
1 & $1\,536$ & $1.99\times10^{12}$ & 22 & $10\,752$ & $7.44\times10^{11}$\\
2 & $48$ & $5.74\times10^{13}$ & 23 & $12\,960$ & $7.48\times10^{11}$\\
3 & $288$ & $8.70\times10^{13}$ & 24 & $32$ & $4.89\times10^{12}$\\
4 & $384$ & $1.30\times10^{12}$ & 25 & $36$ & $1.23\times10^{14}$\\
5 & $2\,688$ & $1.74\times10^{11}$ & 26 & $24$ & $1.64\times10^{15}$\\
6 & $32$ & $4.20\times10^{13}$ & 27 & $128$ & $8.44\times10^{12}$\\
7 & $80$ & $5.65\times10^{13}$ & 28 & $96$ & $1.38\times10^{13}$\\
8 & $2\,304$ & $2.03\times10^{10}$ & 29 & $96$ & $2.17\times10^{13}$\\
9 & $24$ & $4.91\times10^{13}$ & 30 & $240$ & $4.23\times10^{14}$\\
10 & $96$ & $1.95\times10^{13}$ & 31 & $12$ & $2.91\times10^{13}$\\
11 & $384$ & $1.71\times10^{13}$ & 32 & $24$ & $5.09\times10^{14}$\\
12 & $18$ & $5.60\times10^{15}$ & 33 & $128$ & $5.57\times10^{12}$\\
13 & $64$ & $5.91\times10^{13}$ & 34 & $32$ & $3.25\times10^{14}$\\
14 & $48$ & $1.38\times10^{15}$ & 35 & $34$ & $6.23\times10^{13}$\\
15 & $36$ & $8.35\times10^{15}$ & 36 & $48$ & $3.62\times10^{13}$\\
16 & $48$ & $2.38\times10^{12}$ & 37 & $64$ & $4.71\times10^{13}$\\
17 & $384$ & $1.50\times10^{13}$ & 38 & $48$ & $3.34\times10^{13}$\\
18 & $864$ & $3.03\times10^{12}$ & 39 & $34\,560$ & $8.99\times10^{9}$\\
19 & $8$ & $5.95\times10^{14}$ & 40 & $6$ & $4.54\times10^{15}$\\
20 & $96$ & $2.78\times10^{14}$ & & &\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
By Proposition~\ref{prop:two} it suffices that no code~$Y_k$ has a solution. The searches satisfy the
hypothesis of Lemma~\ref{lem:lts}, so each of them would report a solution if there were one, and
by~\S\ref{ssec:two-res} none does.
\end{proof}

\FloatBarrier
\section{Verification}\label{sec:verification}

Table~\ref{tab:summary} lists, for each result, the computation that its proof uses, its size and
outcome, and how the result was checked. The paragraphs after the table describe the second
programs and the other checks. An implementation is independent if it shares no code with the program
it checks, and a removal certificate exhibits, for a child removed by a search, a word of weight less
than~$16$ in the code of a completion of the child. The reductions were tested on explicit codes, and the programs were run on test
instances with known solutions, which they find. The README of the archive gives every check in
detail, with its outcome and files, the tests of individual components, implementation details of the
searches such as their splitting into parts, and the running times.

\begin{table}[ht]
\caption{The computations of the proofs and how they were checked. The rows are
Theorems~\ref{thm:A}--\ref{thm:D} and Proposition~\ref{prop:klein}.}\label{tab:summary}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright}X>{\raggedright}p{0.16\textwidth}>{\raggedright}p{0.14\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
& object searched & size & outcome & checked by\\\midrule
A & $7\times7$ unitary matrices over~$\F_{16}$ in normal form, row by row (\S\ref{ssec:search}) &
$2.15\times10^{10}$ partial matrices (Table~\ref{tab:five}) & no partial matrix with six rows & an
independent implementation with its own normal form; the $192$ five-row matrices re-checked by
independently written code\\\addlinespace[2pt]
B & labellings of each class by the points of the Golay code (\S\ref{ssec:label}) &
$13\,485\,816$ classes; $4.37\times10^{14}$ nodes of point placement & no valid labelling & the
octad-growth program on every class; the coverage of both runs checked by two independent programs;
an independent solver on $5\,711$ classes\\\addlinespace[2pt]
C & Hermitian self-dual $[24,12,8]$ codes over~$\F_4$ (\S\ref{sec:class}) & $13\,485\,816$ classes &
the counts of Theorem~\ref{thm:C} & a second classification program with the same classes and
invariants; the double count of the proof of Theorem~\ref{thm:C}\\\addlinespace[2pt]
D & forms modulo~$G_0$ on each of the $41$ codes~$Y_k$ (\S\ref{ssec:two-search}) &
Table~\ref{tab:two} & no solution & an independent program for $Y_8$, $Y_{18}$, $Y_{22}$, $Y_{23}$
and~$Y_{39}$; for all $41$, partial reruns with the reference program and independently written
checks of instances, programs and coverage; a parity certificate for~$Y_{39}$\\\addlinespace[2pt]
\ref{prop:klein} & $\beta$-invariant forms on~$Y_k$, $119$ instances (\S\ref{ssec:searches}) &
$6.08\times10^{10}$ nodes & no solution & a second, independent implementation, also with a second
basis order; the guess-and-determine program on $113$ instances; removal certificates\\\bottomrule
\end{tabularx}
\end{table}

\smallskip\noindent\emph{Theorem~\ref{thm:A}.}
The independent implementation was written from the statement of Proposition~\ref{prop:finite}, with
its own normal form, and it also found no partial matrix with six rows.

\smallskip\noindent\emph{Theorem~\ref{thm:B}.}
The octad-growth program builds the Golay code on~$X$ as a code spanned by octads, using sextets.
Every $4$-set of points lies in exactly one sextet, a partition of the points into six $4$-sets any
two of which form an octad \cite[Sect.~9]{Con99b}. Each step adds the unique octad through a chosen
$5$-set, the unique tetrad of a sextet that contains a chosen point, or the unique set of octads
disjoint from an octad~$R$. A candidate must keep the code doubly even with minimum weight at
least~$8$, and each new word must be legal: a new octad must not be forbidden, and a new dodecad must
not be the support of a word of weight~$12$. The first octad~$O_1$ passes through a $5$-set~$F_0$
chosen from the supports of~$E$. The second octad~$O_2$ passes through $T\cup\{x\}$, with $T$ a
$4$-subset of~$O_1$ and $x\notin O_1$, and meets $O_1$ exactly in~$T$. Then $A=O_1\setminus T$ and
$B=O_2\setminus T$ are tetrads of the sextet of~$T$. The program branches over the candidates for the
tetrad~$C$ of this sextet that contains a chosen one of the remaining $12$ points. These are the
$4$-sets~$C$ of remaining points that contain the chosen point and make $T\cup C$, $A\cup C$,
$B\cup C$ and the complement~$R$ of $T\cup A\cup B\cup C$ octads that are not forbidden. In a Golay
code, $R$ is the union of the other two tetrads. The $30$ octads disjoint from~$R$ are the hyperplanes
of the affine space $\mathrm{AG}(4,2)$ on the complement of~$R$ (\S\ref{ssec:label}). They span the
$5$-dimensional code~$D$ supported on the complement of~$R$, and together with the all-one word of
length~$24$ they span a code of dimension~$6$. They are the six unions of two of $T,A,B,C$ and $24$
octads that meet each of $T,A,B,C$ in two points. The program enumerates every such structure whose
octads are not forbidden, using tables of forbidden pairs computed from the supports of~$E$. It also
requires a split of~$R$ into two $4$-sets each of which, in place of~$C$, satisfies the same octad
conditions and admits such a structure. In a Golay code the other two tetrads of the sextet form such
a split. For each structure, the code of dimension~$6$ that it spans with the all-one word is
extended one generator at a time. Each step adds the octad through the $5$-set with the fewest
candidates among the first $24$ uncovered $5$-sets $T'\cup\{x\}$ in a fixed order, where $T'$ runs
over the $4$-subsets of the last octad added (of~$O_1$ at the first extension step) and $x$ over the
points outside that octad. If all of these $5$-sets are covered, the first uncovered $5$-set in a
fixed order is used. Each new word of the code
is checked when its generator is added. A word of weight $8$ or~$16$ is accepted only if the octad, or
the complementary octad, is not forbidden. A word of weight~$12$ is accepted only if neither it nor
its complement is the support of a word of weight~$12$. Words of other weights are rejected. So at
dimension~$12$ all $759$ octads and $2\,576$ dodecads of the code have been checked. Every step is
complete: a Golay code that contains the partial structure has exactly one octad through the chosen
$5$-set, exactly one tetrad of the sextet of~$T$ through the chosen point and exactly one set of $30$
octads disjoint from~$R$, and these are among the candidates.

Unlike point placement, the octad-growth program uses automorphisms of~$E$. For codes with
$|\Aut_{\mathrm{Mon}}(E)|>3$, the first level runs only over representatives of the orbits of a
group~$\Gamma$ of coordinate permutations on the octads through~$F_0$. The group~$\Gamma$ is induced
on the coordinates by the automorphism group, computed with nauty~\cite{MP14}, of a graph with three
vertices per coordinate, for the scalings, and one vertex for each word of weight~$8$ of~$E$. The
vertices of the coordinates of~$F_0$ form a separate cell, so that $\Gamma$ fixes $F_0$ as a set. When
the words of weight~$8$ span~$E$, $\Gamma$ is the setwise stabiliser of~$F_0$ in
$\Aut_{\mathrm{Mon}}(E)$, acting by its coordinate permutations, and the reduction is sound because
automorphisms of~$E$ preserve the forbidden sets. A rank computation shows that, among the
$69\,449$ classes with $|\Aut_{\mathrm{Mon}}(E)|>3$, exactly two have words of weight~$8$ that span
only a subcode of dimension~$11$ ($|\Aut_{\mathrm{Mon}}(E)|=288$, $\beta=57$ and
$|\Aut_{\mathrm{Mon}}(E)|=9216$, $\beta=93$). For these two classes the reduction is still valid,
because the group used preserves all supports of weight $8$, $10$ and~$12$ of both codes, which we
checked by computer, and re-tests of both classes without the reduction found no solution. The
octad-growth run decided each class exactly once in the part to which it was assigned and found no
solution.

\smallskip\noindent\emph{Theorem~\ref{thm:C}.}
A second classification program, with its own implementation of the canonical form, repeats the
classification. Stage~(i) uses the same method in both programs. In stage~(ii) the second program
chooses the images of a basis one at a time, each minimal in its orbit under the stabiliser of the
earlier ones. It keeps a code if the multiset of intersection sizes for~$e_1$ is the lexicographically
smallest among the words of weight~$8$, without a tie-break, and it removes all duplicates by class
keys. It uses the canonical form of the first program only to compare the final lists. Both programs
gave the same $13\,485\,816$ classes, with identical multisets of (class key, order of the monomial
automorphism group, $A_8$, self-conjugacy). The second program also counted $N(E_B)$ before the
acceptance test, with its own enumeration, and for every~$E_B$ its count agreed with that of the
first.

\smallskip\noindent\emph{Theorem~\ref{thm:D}.}
The searches were run with several versions of one program, which were tested to give the same output
as one of them, the \emph{reference program}. No independent search was made for the $36$ codes
other than $Y_8$, $Y_{18}$, $Y_{22}$, $Y_{23}$ and~$Y_{39}$. For them the checks of
Table~\ref{tab:summary} test the instance files, the program versions and the coverage of the runs,
and rerun selected parts with the reference program. In the independent program, written from a statement
of the problem, $\Aut(Y)$ acts by affine maps on the values of $31$ to $40$ linear functions
$B(x,x')$ with $x\cap x'=\emptyset$. The program keeps the smallest value in each orbit that passes
the constraints these functions decide, with further reductions for three of the codes, and
completes the form by a depth-first search. For~$Y_{39}$ a parity certificate excludes every form
without a search. The number of pairs $(y,e)$ with $|y|=8$, $|e|=2$, $e\cap\supp y=\emptyset$ and
$(\ip{e}{x_j})_j=s_y(B)$, plus the number of words $y$ of weight~$12$ with $s_y(B)=0$, is odd for
every form~$B$, so every form violates a constraint. The parity of this number is a polynomial of
degree at most~$6$ in affine coordinates on the $119$-dimensional space of cosets of~$G_0$. Indeed,
for a word $y$ of weight~$12$ the coordinate of $s_y(B)$ at the word $\mathbf 1+y$ of~$Y_y$ is fixed
by~\eqref{eq:diag}, so the indicator of $s_y(B)=0$ is a product of six affine factors, and the
contribution of each word of weight~$8$ has degree~$4$, as a computation of its table shows. So it
suffices to evaluate the parity at the $3\,660\,967\,171$ points of weight at most~$6$, and this was
done twice, in different coordinates.

\smallskip\noindent\emph{Proposition~\ref{prop:klein}.}
The reference program contains most of the code of the program of~\S\ref{ssec:searches}, so the main
runs of Proposition~\ref{prop:klein} and of Theorem~\ref{thm:D} are not independent of each other.
A second implementation of the search of~\S\ref{ssec:searches}, written from a statement of the
problem and independent of the other programs, uses the constraint words with the sets~$E_{|y|}$ of
Lemma~\ref{lem:distance}. It takes as the level of a syndrome~$s_y$ the largest index~$i$ with $w_i$
in the expansion of~$y$, an upper bound for the level of~\S\ref{ssec:searches}. It was run on all
$119$ instances with two different basis orders, and neither run found a solution.

A guess-and-determine program provides a check by a different method. It uses only the
$17$-dimensional span of the forms~$D_R$, so its search space has dimension $N+1$ and contains two
forms from each coset of~$G$. Its variables are the coordinates of this space. For each constraint
word of weight at most~$14$ it keeps the $m$ affine forms of~$s_y$, reduced modulo the linear
equations fixed so far, and the set of syndromes outside the bad set (with the larger sets
of~\S\ref{ssec:searches}) that are consistent with the linear relations among the reduced forms. It
branches on the word with the smallest value of $\log_2(\text{number of consistent
syndromes})/(\text{rank of the reduced forms})$, adds the equations of each consistent syndrome in
turn, and propagates words with a single consistent syndrome. A branch ends when some word has no
consistent syndrome. At a leaf the program solves all equations and checks every constraint word
against the original forms. It was run on the $113$ instances other than the six with the largest
search trees in the second implementation and found no solution.

The extended quadratic residue codes of lengths $48$, $72$ and~$80$ are doubly-even self-dual with
minimum weights $12$, $12$ and~$16$ \cite[Sect.~12.1]{RS98}. Their automorphism groups contain
$\mathrm{PSL}(2,q)$ for $q=47,71,79$. Since $q\equiv3\pmod4$, the involutions of $\mathrm{PSL}(2,q)$
have no fixed points on the projective line, so a Klein four-subgroup acts freely on the coordinates.
For such a subgroup we form $Y$ and~$\beta$ as in Section~\ref{sec:klein} and run the programs of
Proposition~\ref{prop:klein} with~$16$ replaced by the minimum weight of the code. If the reduction
and the programs are correct, the form of the known code is among the solutions. At length~$48$ the
searches are complete. At lengths $72$ and~$80$ some variables are fixed to the values of the known
code and the rest are searched.

\smallskip\noindent\emph{Inputs from the literature.}
The proofs use the following published results, which are not re-proved here. Theorem~\ref{thm:A}
uses the cycle type of an automorphism of order~$5$~\cite{CP82}, the decomposition results quoted
in~\S\ref{ssec:decomp}, and the classification of the doubly-even self-dual codes of length~$16$ with
the mass formula~\cite{RS98}. Theorem~\ref{thm:B} uses the absence of fixed points~\cite{Bou04}, the
decomposition results quoted in~\S\ref{ssec:three-decomp}, the bound $d\le2\lfloor n/6\rfloor+2$ for Hermitian self-dual codes of
length~$n$~\cite{MOSW78}, the non-existence of a Hermitian self-dual $[24,12,10]$ code~\cite{LP90}, and
the uniqueness of the extended Golay code, which enters through~\cite[Lemma~3.1]{FN12}.
Theorem~\ref{thm:D} uses (L2) and~(L3) of Section~\ref{sec:klein}, and Proposition~\ref{prop:klein}
uses (L1)--(L3). The Main Theorem also uses the list of possible automorphism groups~\cite{Bor15}
and~(L1). Theorem~\ref{thm:C} uses none of them. Beyond these results each proof rests on its
computations.

\smallskip\noindent\emph{Formal verification.}
The deduction of the Main Theorem is formalized in Lean~4 with Mathlib. The Lean theorem has twelve
explicit hypotheses. Nine of them state results listed above, some in a weaker form, with those
of~\cite{LP90} and~\cite{MOSW78} combined into one. The other three state the outcomes of the
computations: Proposition~\ref{prop:finite} (row~A of Table~\ref{tab:summary}), that no Hermitian
self-dual $[24,12,8]$ code over~$\F_4$ has a valid Golay code on its coordinates (rows B and~C), and
that no code~$Y_k$ has a solution (row~D). The rest of the deduction is proved in Lean, including
the decompositions under automorphisms of prime order, the reductions to the three computations and
the final step. Lean also proves Lemma~\ref{lem:normal}, Lemma~\ref{lem:nf} with the facts
about~$M_{24}$ that it needs, Lemma~\ref{lem:lts} with both symmetry tests, and the reduction of
Proposition~\ref{prop:instances} from codes to instances. It checks neither the cited results nor
the computations. The proofs depend only on the standard axioms of Lean and were checked with Lean
version 4.35.0-rc3 and Mathlib commit \texttt{c55e6e786f49}. The Lean files are in the directory
\texttt{lean/} of the archive.

\section*{Data and code availability}
The archive at \href{https://doi.org/10.5281/zenodo.23789974}{doi:10.5281/zenodo.23789974} holds the
programs, input files, logs and certificates of the computations and the Lean files of the formal
proof, with a README that describes how
the runs were made and lists the files left out.
\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AMG08}
C.~Aguilar~Melchor and P.~Gaborit, \emph{On the classification of extremal
  $[36,18,8]$ binary self-dual codes}, IEEE Trans. Inform. Theory \textbf{54}
  (2008), no.~10, 4743--4750.

\bibitem{AAHT26}
M.~Altunbulak, F.~Altunbulak~Aksu, R.~Hafezieh, and {\.I}.~Tuvay, \emph{On the
  permutation automorphisms of binary cubic codes}, arXiv:2402.10667, 2026,
  Version 3, 6 January 2026.

\bibitem{AHT25}
F.~Altunbulak~Aksu, R.~Hafezieh, and {\.I}.~Tuvay, \emph{Involutory permutation
  automorphisms of binary linear codes}, J. Algebra Appl. \textbf{24} (2025),
  no.~5, 2550137.

\bibitem{AH23}
M.~Araya and M.~Harada, \emph{Some restrictions on the weight enumerators of
  near-extremal ternary self-dual codes and quaternary {H}ermitian self-dual
  codes}, Des. Codes Cryptogr. \textbf{91} (2023), no.~5, 1813--1843.

\bibitem{BBDNS03}
A.~Bonnecaze, A.~D. Bracco, S.~T. Dougherty, L.~R. Nochefranca, and
  P.~Sol{\'e}, \emph{Cubic self-dual binary codes}, IEEE Trans. Inform. Theory
  \textbf{49} (2003), no.~9, 2253--2259.

\bibitem{Bor12}
M.~Borello, \emph{The automorphism group of a self-dual $[72,36,16]$ binary
  code does not contain elements of order 6}, IEEE Trans. Inform. Theory
  \textbf{58} (2012), no.~12, 7240--7245.

\bibitem{Bor14}
\bysame, \emph{The automorphism group of a self-dual $[72,36,16]$ code is not
  an elementary abelian group of order 8}, Finite Fields Appl. \textbf{25}
  (2014), 1--7.

\bibitem{Bor15}
\bysame, \emph{On automorphism groups of binary linear codes}, Topics in Finite
  Fields, Contemp. Math., vol. 632, Amer. Math. Soc., Providence, RI, 2015,
  pp.~29--41.

\bibitem{BDN13}
M.~Borello, F.~Dalla~Volta, and G.~Nebe, \emph{The automorphism group of a
  self-dual $[72,36,16]$ code does not contain {$\mathcal{S}_3$},
  {$\mathcal{A}_4$} or {$D_8$}}, Adv. Math. Commun. \textbf{7} (2013), no.~4,
  503--510.

\bibitem{Bou02}
S.~Bouyuklieva, \emph{On the automorphisms of order 2 with fixed points for the
  extremal self-dual codes of length $24m$}, Des. Codes Cryptogr. \textbf{25}
  (2002), no.~1, 5--13.

\bibitem{Bou04}
\bysame, \emph{On the automorphism group of a doubly-even $(72,36,16)$ code},
  IEEE Trans. Inform. Theory \textbf{50} (2004), no.~3, 544--547.

\bibitem{BOW06}
S.~Bouyuklieva, E.~A. O'Brien, and W.~Willems, \emph{The automorphism group of
  a binary self-dual doubly even $[72,36,16]$ code is solvable}, IEEE Trans.
  Inform. Theory \textbf{52} (2006), no.~9, 4244--4248.

\bibitem{BRK17}
S.~Bouyuklieva, R.~Russeva, and E.~Karatash, \emph{On some automorphisms of
  order 3 of the extremal binary codes}, Electron. Notes Discrete Math.
  \textbf{57} (2017), 73--78.

\bibitem{Con99b}
J.~H. Conway, \emph{The {G}olay codes and the {M}athieu groups}, Sphere
  Packings, Lattices and Groups, Springer, New York, third ed., 1999,
  pp.~299--330.

\bibitem{Con99a}
\bysame, \emph{Three lectures on exceptional groups}, Sphere Packings, Lattices
  and Groups, Springer, New York, third ed., 1999, pp.~267--298.

\bibitem{CP82}
J.~H. Conway and V.~Pless, \emph{On primes dividing the group order of a
  doubly-even $(72,36,16)$ code and the group order of a quaternary
  $(24,12,10)$ code}, Discrete Math. \textbf{38} (1982), no.~2--3, 157--162.

\bibitem{CPS79}
J.~H. Conway, V.~Pless, and N.~J.~A. Sloane, \emph{Self-dual codes over {GF}(3)
  and {GF}(4) of length not exceeding 16}, IEEE Trans. Inform. Theory
  \textbf{25} (1979), no.~3, 312--322.

\bibitem{DGHS99}
S.~T. Dougherty, P.~Gaborit, M.~Harada, and P.~Sol{\'e}, \emph{Type {II} codes
  over $\mathbf{F}_2+u\mathbf{F}_2$}, IEEE Trans. Inform. Theory \textbf{45}
  (1999), no.~1, 32--45.

\bibitem{DKY13}
S.~T. Dougherty, S.~Karadeniz, and B.~Yildiz, \emph{The automorphism group of
  the doubly-even $[72,36,16]$ code can only be of order 1, 3 or 5},
  arXiv:1303.4920, 2013, Withdrawn by the authors (v2, 25 March 2013).

\bibitem{FN12}
T.~Feulner and G.~Nebe, \emph{The automorphism group of an extremal
  $[72,36,16]$ code does not contain {$Z_7$}, {$Z_3\times Z_3$}, or
  {$D_{10}$}}, IEEE Trans. Inform. Theory \textbf{58} (2012), no.~11,
  6916--6924.

\bibitem{Har24}
M.~Harada, \emph{A method for constructing quaternary {H}ermitian self-dual
  codes and an application to quantum codes}, Des. Codes Cryptogr. \textbf{92}
  (2024), no.~10, 2927--2948.

\bibitem{HLMT10}
M.~Harada, C.~Lam, A.~Munemasa, and V.~D. Tonchev, \emph{Classification of
  generalized {H}adamard matrices {$H(6,3)$} and quaternary {H}ermitian
  self-dual codes of length 18}, Electron. J. Combin. \textbf{17} (2010), R171.

\bibitem{HMdb}
M.~Harada and A.~Munemasa, \emph{Database of self-dual codes},
  \url{https://www.math.is.tohoku.ac.jp/~mharada/selfdualcodes.htm}, Binary
  page research/codes/sd2.htm (length 36, minimum weight 8: 41 codes);
  Hermitian GF(4) page research/codes/hsd4.htm. Accessed 20 October 2026.

\bibitem{HM11}
\bysame, \emph{Classification of quaternary {H}ermitian self-dual codes of
  length 20}, IEEE Trans. Inform. Theory \textbf{57} (2011), no.~6, 3758--3762.

\bibitem{HM12}
\bysame, \emph{Classification of self-dual codes of length 36}, Adv. Math.
  Commun. \textbf{6} (2012), no.~2, 229--235.

\bibitem{Huf82}
W.~C. Huffman, \emph{Automorphisms of codes with applications to extremal
  doubly even codes of length 48}, IEEE Trans. Inform. Theory \textbf{28}
  (1982), no.~3, 511--521.

\bibitem{HY87}
W.~C. Huffman and V.~Yorgov, \emph{A $[72,36,16]$ doubly even code does not
  have an automorphism of order 11}, IEEE Trans. Inform. Theory \textbf{33}
  (1987), no.~5, 749--752, Correspondence.

\bibitem{Jan22}
G.~Janusz, \emph{Solution of the $[72, 36,16]$ problem}, arXiv:2210.02551,
  2022, Withdrawn by the author (v2, 9 November 2022).

\bibitem{LP90}
C.~W.~H. Lam and V.~Pless, \emph{There is no $(24,12,10)$ self-dual quaternary
  code}, IEEE Trans. Inform. Theory \textbf{36} (1990), no.~5, 1153--1156.

\bibitem{MOSW78}
F.~J. MacWilliams, A.~M. Odlyzko, N.~J.~A. Sloane, and H.~N. Ward,
  \emph{Self-dual codes over {GF}(4)}, J. Combin. Theory Ser. A \textbf{25}
  (1978), no.~3, 288--318.

\bibitem{MS77ch20}
F.~J. MacWilliams and N.~J.~A. Sloane, \emph{The {G}olay codes}, The Theory of
  Error-Correcting Codes, North-Holland, Amsterdam, 1977, pp.~634--650.

\bibitem{MS73}
C.~L. Mallows and N.~J.~A. Sloane, \emph{An upper bound for self-dual codes},
  Information and Control \textbf{22} (1973), no.~2, 188--200.

\bibitem{MP14}
B.~D. McKay and A.~Piperno, \emph{Practical graph isomorphism, {II}}, J.
  Symbolic Comput. \textbf{60} (2014), 94--112.

\bibitem{Nebe12}
G.~Nebe, \emph{An extremal $[72,36,16]$ binary code has no automorphism group
  containing {$Z_2\times Z_4$}, {$Q_8$}, or {$Z_{10}$}}, Finite Fields Appl.
  \textbf{18} (2012), no.~3, 563--566.

\bibitem{OW11}
E.~A. O'Brien and W.~Willems, \emph{On the automorphism group of a binary
  self-dual doubly even $[72,36,16]$ code}, IEEE Trans. Inform. Theory
  \textbf{57} (2011), no.~7, 4445--4451.

\bibitem{Pless82}
V.~Pless, \emph{23 does not divide the order of the group of a $(72,36,16)$
  doubly even code}, IEEE Trans. Inform. Theory \textbf{28} (1982), no.~1,
  113--117, Correspondence.

\bibitem{PT82}
V.~Pless and J.~G. Thompson, \emph{17 does not divide the order of the group of
  a $(72,36,16)$ doubly even code}, IEEE Trans. Inform. Theory \textbf{28}
  (1982), no.~3, 537--541, Correspondence.

\bibitem{RS98}
E.~M. Rains and N.~J.~A. Sloane, \emph{Self-dual codes}, Handbook of Coding
  Theory (V.~S. Pless and W.~C. Huffman, eds.), Elsevier, Amsterdam, 1998,
  pp.~177--294.

\bibitem{Sloane73}
N.~J.~A. Sloane, \emph{Is there a $(72,36)$ $d=16$ self-dual code?}, IEEE
  Trans. Inform. Theory \textbf{19} (1973), no.~2, 251, Correspondence.

\bibitem{Yan12}
N.~Yankov, \emph{A putative doubly even $[72,36,16]$ code does not have an
  automorphism of order 9}, IEEE Trans. Inform. Theory \textbf{58} (2012),
  no.~1, 159--163.

\bibitem{Yor06}
V.~Yorgov, \emph{On the automorphism group of a putative code}, IEEE Trans.
  Inform. Theory \textbf{52} (2006), no.~4, 1724--1726.

\bibitem{Yor16}
\bysame, \emph{On automorphisms of order three of a putative $[72,36,16]$
  binary self-dual code}, Talk abstract, 30th Midwestern Conference on
  Combinatorics and Combinatorial Computing (MCCCC30), Illinois State
  University, Normal, IL, October 2016,
  \url{https://about.illinoisstate.edu/MCCCC30/files/2019/11/Yorgov.pdf}.

\bibitem{YY14}
V.~Yorgov and D.~Yorgov, \emph{The automorphism group of a self-dual
  $[72,36,16]$ code does not contain {$Z_4$}}, IEEE Trans. Inform. Theory
  \textbf{60} (2014), no.~6, 3302--3307.

\bibitem{Yor83}
V.~I. Yorgov, \emph{Binary self-dual codes with automorphisms of odd order},
  Problemy Peredachi Informatsii \textbf{19} (1983), no.~4, 11--24, In Russian.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}